\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[type1]{newpxtext}
\usepackage{amsmath,amsthm,amssymb,mathtools}
\usepackage{newpxmath}
\usepackage[letterpaper,textwidth=5.86in,textheight=8.9in,left=0.77in,marginparsep=0.16in,marginparwidth=1.41in]{geometry}
\usepackage{xcolor,microtype,caption,booktabs,tabularx,needspace,enumitem,tikz}
\makeatletter
\def\SourceSansPro@scale{.92}
\makeatother

\DeclareFontSeriesDefault[sf]{bf}{b}
\usepackage[section]{placeins}
\usepackage{adjustbox}
\usetikzlibrary{calc,angles,quotes,arrows.meta,intersections,positioning,decorations.markings,shapes.geometric}
\usepackage[hidelinks,bookmarksnumbered,bookmarksopen,bookmarksopenlevel=1]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{construction}[theorem]{Construction}
\newtheorem{postulate}[theorem]{Postulate}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}

\numberwithin{equation}{section}
\definecolor{ink}{gray}{.065}
\definecolor{secondary}{gray}{.28}
\definecolor{guide}{gray}{.44}
\tikzset{every picture/.append style={line cap=round,line join=round},
 edge/.style={draw=black,line width=.72pt},focus/.style={draw=black,line width=1.4pt},
 aux/.style={draw=guide,line width=.48pt},hidden/.style={draw=guide,dashed,line width=.5pt},
 dot/.style={circle,inner sep=0pt,minimum size=2.4pt,fill=black},
 lab/.style={font=\small,inner sep=2pt}}
\newcommand{\mydot}[3][]{\fill[black] (#2) circle (1.15pt) node[lab,#1] {$#3$};}
\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\bra}[1]{\langle #1\rvert}
\newcommand{\braket}[2]{\langle #1\mathord{\mid}#2\rangle}
\newcommand{\Id}{I}
\newcommand{\E}{\mathbb{E}}
\DeclareMathOperator{\Tr}{tr}

\definecolor{quantumInk}{gray}{.16}
\definecolor{quantumRule}{gray}{.63}
\definecolor{quantumPaper}{gray}{.96}
\newsavebox{\mathpanel}
\newenvironment{modern}{\par\addvspace{6pt plus 1pt minus 1pt}\nobreak\noindent
  \begin{lrbox}{\mathpanel}\begin{minipage}{\dimexpr\linewidth-24pt\relax}
  \fontsize{9.8}{12.45}\selectfont\color{quantumInk}\setlength{\abovedisplayskip}{5pt}
  \setlength{\belowdisplayskip}{4.5pt}
  \setlength{\abovedisplayshortskip}{\abovedisplayskip}
  \setlength{\belowdisplayshortskip}{\belowdisplayskip}
  \ignorespaces
}{\end{minipage}\end{lrbox}\setlength{\fboxsep}{6pt}\hbox{\textcolor{quantumRule}{\vrule width 1pt}\colorbox{quantumPaper}{\hskip 5pt\usebox{\mathpanel}\hskip 6pt}}\par\addvspace{6pt plus 1pt minus 1pt}}
\newcommand{\displaylead}{\par\smallskip\noindent}

\AtBeginEnvironment{proof}{\setlength{\topsep}{5pt plus 1pt minus 1pt}}
 \definecolor{ELcarbon}{gray}{.09}
\definecolor{ELsilver}{gray}{.434}
\colorlet{ELstrong}{ELcarbon}
\colorlet{ELwash}{black!6}
\tikzset{
  EL/.style={line cap=round,line join=round,text=ELcarbon},
  EL line/.style={draw=ELcarbon,line width=.72pt},
  EL given/.style={draw=ELsilver,line width=.52pt},
  EL proof/.style={draw=ELstrong,line width=1.28pt},
  EL letter/.style={font=\fontsize{10}{11}\selectfont,inner sep=2.25pt,outer sep=0pt},
  EL base/.style={EL letter,below, text height=7.1pt,text depth=1.4pt,inner ysep=3.7pt}
}
\newcommand{\ELpoint}[3][]{\fill[ELcarbon] (#2) circle[radius=1.13pt]
  node[EL letter,#1] {$#3$};}

\newcommand{\SolidAtCaption}[1]{\makebox[0pt][l]{\hspace{\marginparsep}\begingroup\small
      \raisebox{\dp\strutbox}[0pt][0pt]{\makebox[\marginparwidth][c]{#1}}\endgroup}}
 \newcommand{\FiveViews}{\par\vskip 16.777pt
\hbox to \marginparwidth{\hfil
\begin{tikzpicture}[EL]
\begin{scope}[yshift=0pt]
\begin{scope}[x=1pt,y=1pt]
\draw[black!41,line width=.37pt,dash pattern=on 1.65pt off 1.25pt]
  (-29.142,-8.282)--(21.333,-4.782);
\draw[ELcarbon,line width=.61pt]
  (-0.000,30.910)--(7.809,-17.846)
  (-0.000,30.910)--(-29.142,-8.282)
  (-0.000,30.910)--(21.333,-4.782)
  (7.809,-17.846)--(-29.142,-8.282)
  (7.809,-17.846)--(21.333,-4.782);
\fill[ELcarbon] (7.809,-17.846) circle[radius=0.81pt] (-29.142,-8.282) circle[radius=0.81pt] (21.333,-4.782) circle[radius=0.81pt];
\fill[ELcarbon] (-0.000,30.910) circle[radius=1.19pt] node[above,inner sep=1.8pt,font=\small] {$B$};
\node[font=\normalfont\footnotesize,anchor=base,inner sep=0pt,text=ELcarbon] at (0,-29.4457) {Tetrahedron};
\end{scope}
\end{scope}
\begin{scope}[yshift=-81.63pt]
\begin{scope}[x=1pt,y=1pt]
\draw[black!41,line width=.37pt,dash pattern=on 1.65pt off 1.25pt]
  (0.000,30.910)--(-7.198,8.070)
  (0.000,-30.910)--(-7.198,8.070)
  (-7.198,8.070)--(-31.180,-1.863)
  (-7.198,8.070)--(31.180,1.863);
\draw[ELcarbon,line width=.61pt]
  (0.000,30.910)--(7.198,-8.070)
  (0.000,30.910)--(-31.180,-1.863)
  (0.000,30.910)--(31.180,1.863)
  (0.000,-30.910)--(7.198,-8.070)
  (0.000,-30.910)--(-31.180,-1.863)
  (0.000,-30.910)--(31.180,1.863)
  (7.198,-8.070)--(-31.180,-1.863)
  (7.198,-8.070)--(31.180,1.863);
\fill[black!56] (-7.198,8.070) circle[radius=0.66pt];
\fill[ELcarbon] (0.000,-30.910) circle[radius=0.81pt] (7.198,-8.070) circle[radius=0.81pt] (-31.180,-1.863) circle[radius=0.81pt] (31.180,1.863) circle[radius=0.81pt];
\fill[ELcarbon] (0.000,30.910) circle[radius=1.19pt] node[above,inner sep=1.8pt,font=\small] {$B$};
\node[font=\normalfont\footnotesize,anchor=base,inner sep=0pt,text=ELcarbon] at (0,-42.5096) {Octahedron};
\end{scope}
\end{scope}
\begin{scope}[yshift=-176.40pt]
\begin{scope}[x=1pt,y=1pt]
\draw[black!41,line width=.37pt,dash pattern=on 1.65pt off 1.25pt]
  (-29.945,11.255)--(-11.788,-3.115)
  (18.157,16.539)--(-11.788,-3.115)
  (-11.788,-3.115)--(0.000,-30.910);
\draw[ELcarbon,line width=.61pt]
  (-0.000,30.910)--(11.788,3.115)
  (-0.000,30.910)--(-29.945,11.255)
  (-0.000,30.910)--(18.157,16.539)
  (11.788,3.115)--(-18.157,-16.539)
  (11.788,3.115)--(29.945,-11.255)
  (-29.945,11.255)--(-18.157,-16.539)
  (-18.157,-16.539)--(0.000,-30.910)
  (18.157,16.539)--(29.945,-11.255)
  (29.945,-11.255)--(0.000,-30.910);
\fill[black!56] (-11.788,-3.115) circle[radius=0.66pt];
\fill[ELcarbon] (11.788,3.115) circle[radius=0.81pt] (-29.945,11.255) circle[radius=0.81pt] (-18.157,-16.539) circle[radius=0.81pt] (18.157,16.539) circle[radius=0.81pt] (29.945,-11.255) circle[radius=0.81pt] (0.000,-30.910) circle[radius=0.81pt];
\fill[ELcarbon] (-0.000,30.910) circle[radius=1.19pt] node[above,inner sep=1.8pt,font=\small] {$B$};
\node[font=\normalfont\footnotesize,anchor=base,inner sep=0pt,text=ELcarbon] at (0,-42.5096) {Cube};
\end{scope}
\end{scope}
\begin{scope}[yshift=-271.17pt]
\begin{scope}[x=1pt,y=1pt]
\draw[black!41,line width=.37pt,dash pattern=on 1.65pt off 1.25pt]
  (-0.000,30.910)--(6.924,21.011)
  (-10.722,-6.955)--(0.000,-30.910)
  (-10.722,-6.955)--(21.925,-9.062)
  (-10.722,-6.955)--(-28.552,-14.340)
  (-10.722,-6.955)--(6.924,21.011)
  (-10.722,-6.955)--(-24.273,17.749)
  (0.000,-30.910)--(21.925,-9.062)
  (28.552,14.340)--(21.925,-9.062)
  (28.552,14.340)--(6.924,21.011)
  (21.925,-9.062)--(6.924,21.011)
  (21.925,-9.062)--(24.273,-17.749)
  (6.924,21.011)--(-24.273,17.749);
\draw[ELcarbon,line width=.61pt]
  (-0.000,30.910)--(10.722,6.955)
  (-0.000,30.910)--(28.552,14.340)
  (-0.000,30.910)--(-21.925,9.062)
  (-0.000,30.910)--(-24.273,17.749)
  (10.722,6.955)--(28.552,14.340)
  (10.722,6.955)--(-21.925,9.062)
  (10.722,6.955)--(24.273,-17.749)
  (10.722,6.955)--(-6.924,-21.011)
  (0.000,-30.910)--(-28.552,-14.340)
  (0.000,-30.910)--(24.273,-17.749)
  (0.000,-30.910)--(-6.924,-21.011)
  (28.552,14.340)--(24.273,-17.749)
  (-21.925,9.062)--(-28.552,-14.340)
  (-21.925,9.062)--(-24.273,17.749)
  (-21.925,9.062)--(-6.924,-21.011)
  (-28.552,-14.340)--(-24.273,17.749)
  (-28.552,-14.340)--(-6.924,-21.011)
  (24.273,-17.749)--(-6.924,-21.011);
\fill[black!56] (-10.722,-6.955) circle[radius=0.66pt] (21.925,-9.062) circle[radius=0.66pt] (6.924,21.011) circle[radius=0.66pt];
\fill[ELcarbon] (10.722,6.955) circle[radius=0.81pt] (0.000,-30.910) circle[radius=0.81pt] (28.552,14.340) circle[radius=0.81pt] (-21.925,9.062) circle[radius=0.81pt] (-28.552,-14.340) circle[radius=0.81pt] (24.273,-17.749) circle[radius=0.81pt] (-24.273,17.749) circle[radius=0.81pt] (-6.924,-21.011) circle[radius=0.81pt];
\fill[ELcarbon] (-0.000,30.910) circle[radius=1.19pt] node[above,inner sep=1.8pt,font=\small] {$B$};
\node[font=\normalfont\footnotesize,anchor=base,inner sep=0pt,text=ELcarbon] at (0,-42.5096) {Icosahedron};
\end{scope}
\end{scope}
\begin{scope}[yshift=-365.94pt]
\begin{scope}[x=1pt,y=1pt]
\draw[black!41,line width=.37pt,dash pattern=on 1.65pt off 1.25pt]
  (1.179,18.106)--(9.203,-2.867)
  (1.179,18.106)--(13.713,27.268)
  (1.179,18.106)--(-20.281,16.084)
  (-25.519,-6.138)--(-7.296,-17.850)
  (-25.519,-6.138)--(-29.484,-11.959)
  (-25.519,-6.138)--(-20.281,16.084)
  (26.697,-6.666)--(9.203,-2.867)
  (0.000,-30.910)--(-7.296,-17.850)
  (9.203,-2.867)--(-7.296,-17.850)
  (-21.009,23.997)--(-20.281,16.084);
\draw[ELcarbon,line width=.61pt]
  (-0.000,30.910)--(7.296,17.850)
  (-0.000,30.910)--(13.713,27.268)
  (-0.000,30.910)--(-21.009,23.997)
  (-26.697,6.666)--(-9.203,2.867)
  (-26.697,6.666)--(-29.484,-11.959)
  (-26.697,6.666)--(-21.009,23.997)
  (25.519,6.138)--(7.296,17.850)
  (25.519,6.138)--(29.484,11.959)
  (25.519,6.138)--(20.281,-16.084)
  (-1.179,-18.106)--(-9.203,2.867)
  (-1.179,-18.106)--(-13.713,-27.268)
  (-1.179,-18.106)--(20.281,-16.084)
  (26.697,-6.666)--(29.484,11.959)
  (26.697,-6.666)--(21.009,-23.997)
  (0.000,-30.910)--(-13.713,-27.268)
  (0.000,-30.910)--(21.009,-23.997)
  (7.296,17.850)--(-9.203,2.867)
  (13.713,27.268)--(29.484,11.959)
  (-29.484,-11.959)--(-13.713,-27.268)
  (20.281,-16.084)--(21.009,-23.997);
\fill[black!56] (1.179,18.106) circle[radius=0.66pt] (-25.519,-6.138) circle[radius=0.66pt] (9.203,-2.867) circle[radius=0.66pt] (-7.296,-17.850) circle[radius=0.66pt] (-20.281,16.084) circle[radius=0.66pt];
\fill[ELcarbon] (-26.697,6.666) circle[radius=0.81pt] (25.519,6.138) circle[radius=0.81pt] (-1.179,-18.106) circle[radius=0.81pt] (26.697,-6.666) circle[radius=0.81pt] (0.000,-30.910) circle[radius=0.81pt] (7.296,17.850) circle[radius=0.81pt] (-9.203,2.867) circle[radius=0.81pt] (13.713,27.268) circle[radius=0.81pt] (29.484,11.959) circle[radius=0.81pt] (-29.484,-11.959) circle[radius=0.81pt] (-13.713,-27.268) circle[radius=0.81pt] (-21.009,23.997) circle[radius=0.81pt] (20.281,-16.084) circle[radius=0.81pt] (21.009,-23.997) circle[radius=0.81pt];
\fill[ELcarbon] (-0.000,30.910) circle[radius=1.19pt] node[above,inner sep=1.8pt,font=\small] {$B$};
\node[font=\normalfont\footnotesize,anchor=base,inner sep=0pt,text=ELcarbon] at (0,-42.5096) {Dodecahedron};
\end{scope}
\end{scope}
\end{tikzpicture}\hfil}}
 \usepackage[final]{proofnote-cover}
\newcommand{\coverhead}[1]{{\normalfont\bfseries\scshape #1}\par\vspace{-0.25\baselineskip}}
\newcommand{\paperauthor}{Robert R. MacGregor}
\hypersetup{pdftitle={On Euclid, a fair coin, and the five solids},pdfsubject={Geometry and the probabilities of qubits and qutrits}}
\hypersetup{pdfauthor={\paperauthor}}
\usepackage{leannote}
\leannotekind{postulate}{Assumed.}
\usepackage{etoolbox}
\patchcmd{\paragraph}{-1em}{-.5em}{}{\PackageWarning{paper}{Paragraph spacing not patched}}
\renewcommand{\refname}{References}

\makeatletter
\let\paper@cite\cite
\renewcommand{\cite}[1]{\unskip\Hy@raisedlink{\hypertarget{passage.#1}{}}\paper@cite{#1}}
\renewcommand{\@cite}[2]{\textsuperscript{\normalfont\sffamily\color{secondary}#1}}
\let\paper@item\bibitem
\let\paper@key\@empty
\renewcommand{\bibitem}[1]{\def\paper@key{#1}\paper@item{#1}}
\renewcommand{\@biblabel}[1]{{\sffamily\bfseries\color{secondary}\ifx\paper@key\@empty#1\else\hyperlink{passage.\paper@key}{#1}\fi}}
\patchcmd{\thebibliography}{\section*{\refname}}{\section*{\refname}\phantomsection\addcontentsline{toc}{section}{\refname}}{}{\PackageWarning{paper}{Notes heading not patched}}
\makeatother

\begin{document}
\pagenumbering{roman}
\newgeometry{hmargin={1.55in,1.55in},top=1.1in,bottom=1.0in}
\thispagestyle{empty}
\begingroup
\raggedright
\setlength{\parindent}{0pt}
\setlength{\parskip}{0.55\baselineskip}
{\sffamily\footnotesize AI proof note\hfill v4\enspace$\cdot$\enspace 26 December 2026\par}
\vspace{0.9in}

{\Large On Euclid, a fair coin, and the five solids\par}
\vspace{0.12in}
{\large \paperauthor\par}

\vspace{0.5in}
\coverhead{Abstract}
Suppose Euclid were handed a fair coin. He could draw a chord of a sphere and toss the coin to choose one end. This expository paper carries proof by construction, in Euclid's manner, into a quantum setting, where the points of the sphere represent the pure states of a qubit. A yes-or-no test aimed at the north pole always answers yes there and no at the south pole, with the same chance of yes all round each circle of latitude. Let the chance of yes, averaged over the toss, depend only on the chord's midpoint. Repeated bisection then gives the Born rule, that the chance at any point is its height above the south pole measured in diameters. Choose a point in secret, uniformly among the vertices of an inscribed regular solid or uniformly on the sphere. Test copies of it independently in directions fixed beforehand. How soon can a sequence of answers be more likely for the vertices? It takes three tests for the tetrahedron, four for the octahedron and cube, six for the icosahedron and dodecahedron. Each number is one more than the solid's known strength as a spherical design. Ruling out every vertex takes one test per vertex. A no at each suffices.

\vspace{0.3in}
\coverhead{AI Statement}
The text and mathematics were prepared with Claude (Fable~5.2, Opus~5.5, Opus~5.6), GPT (Astra~6.3, Sol~6.2) and Gemini~4 (Carbon). The numbered statements are formalized in Lean in the models of Appendix~\ref{app:formalization}, with the postulates taken as assumptions.
\emph{Except for this sentence and footnote~\ref{fn:caltrop}, all content herein was generated by AI and has not been understood without AI interpretation.}

\vfill
{\sffamily\footnotesize Text CC BY 4.0\quad Lean code Apache-2.0\\
Lean repository: \href{https://github.com/macgregor-sudo/euclid-and-the-fair-coin}{\nolinkurl{github.com/macgregor-sudo/euclid-and-the-fair-coin}}\\
ORCID: \href{https://orcid.org/0009-0003-1734-8054}{0009-0003-1734-8054}\par}
\endgroup
\clearpage
\restoregeometry
 \clearpage
\pagenumbering{arabic}
\section{A coin for Euclid}\label{sec:introduction}
\leannoteexplain{The margin gives short names of Lean declarations. Appendix~\ref{app:formalization} explains the notes and points to the full list, including the examples.}Suppose Euclid were handed a fair coin. With straightedge and compasses he could bisect a chord of a sphere, and with the coin choose one end. This paper is an expository exploration of where that leads. It carries proof by construction, in the manner of the \emph{Elements}, into a quantum setting, where the points of the sphere represent the pure states of a qubit, the simplest quantum system, and a measurement answers yes or no.

For a fixed test let the chance of yes, averaged over the toss, depend only on the midpoint of the chord. With axial symmetry and certainty at the poles, the chance at each point can be read on the diameter where Euclid compared the edges of the five regular solids.\cite{Euclid} The proof is by repeated bisection, and the reading is the Born rule, which gives the probabilities of quantum measurements (Theorem~\ref{st:6}).

Choose a vertex of a regular tetrahedron uniformly at random and keep it secret. Given the choice, test three copies independently at one fixed vertex. All three answer yes more often than if the copies came from one point drawn uniformly on the sphere. To rule out all four vertices takes four tests. One no at each suffices (Example~\ref{st:22}).

Suppose the vertices are equally likely and rotations of the figure carry any vertex to any other. Aim all \(k\) tests at one vertex. If for the random vertex the chance that all answer yes is the sphere's \(1/(k+1)\), the random vertex and the uniform random point agree on every sequence of answers of length \(k\) in all directions (Theorem~\ref{st:26}).

The main facts about the sphere and the five solids are known, and are retold here. The bisection proof is Jensen's bounded midpoint theorem on the diameter.\cite{Jensen} Agreement between a finite set of points and the sphere is the subject of spherical designs, where Delsarte, Goethals, and Seidel give the five solids as examples.\cite{DGS} Mohammadpour and Waldron give the reduction to one vertex for a uniform orbit of a finite unitary group.\cite{Orbit} That ruling out \(N\) points takes \(N\) copies follows from criteria of Chefles and of Rudolph, Spekkens, and Turner.\cite{CheflesCopies} The exposition looks for these facts in figures, with Euclid's propositions as its tools and those of Archimedes for the area of the sphere.

How soon does a probability change? How soon can one record rule out every vertex? Compare the five solids (Theorem~\ref{st:30}) with nine points on three equilateral triangles (Section~\ref{sec:qutrit}). The shaded notes give the quantum account.

\begin{modern}
A point \(X\) represents a pure qubit state, a ray in \(\mathbb C^2\) spanned by a unit vector \(\ket X\) determined up to phase. For the unit Bloch vector \(x=(x_1,x_2,x_3)\) towards \(X\), the projector onto this ray is
\[
  P_X=\ket X\!\bra X
   =\frac12\begin{pmatrix}1+x_3 & x_1-i x_2\\ x_1+i x_2 & 1-x_3\end{pmatrix}.
\]
Likewise \(b\) points to \(B\). In Masanes and M\"uller's coordinates the test at \(B\) uses \(P_B\) for yes and \(I-P_B\) for no.\cite{Masanes}
\par\smallskip
The nine points in Section~\ref{sec:qutrit} are the Hesse rays in \(\mathbb C^3\). On three copies of one uniformly drawn pure qutrit, the best chance of ruling out all nine is \(1/10\) with a separable effect and \(1/5\) with a joint measurement (Theorem~\ref{st:35}).
\end{modern}
 \Needspace{14\baselineskip}
\section{Two chords with the same midpoint}\label{sec:chords}

\Needspace{6\baselineskip}
\leannote{formal}{\leandecl{diameter_scale}, \leandecl{foot_poles}, \leandecl{scale_turn}.}
\begin{construction}[A scale on the diameter]\label{st:1}
On a sphere in three-dimensional space take a diameter \(AB\) and measure along it
from zero at \(A\) to one at \(B\). From a point \(X\) on the sphere drop a perpendicular
to the diameter. Its foot \(H\) gives the reading \(t=AH/AB\), the same all round the
circle that \(X\) describes in turning about \(AB\). At either pole take \(H\) to be
the pole itself. Figure~\ref{fig:first-squares} shows the scale in a great circle.
\end{construction}
\enlargethispage{.75\baselineskip}\begin{figure}[!ht]
\centering
\begin{adjustbox}{max width=\linewidth}
\begin{tikzpicture}[EL,x=22.6pt,y=22.6pt]
  \pgfmathsetmacro{\rise}{1.2*sqrt(2)}
  \foreach \step/\sx in {1/0,2/6.62,3/13.24}{
    \begin{scope}[shift={(\sx,0)}]
      \coordinate (A) at (0,0);
      \coordinate (B) at (3.6,0);
      \coordinate (X) at (2.4,\rise);
      \coordinate (H) at (2.4,0);
      \ifnum\step=1
        \draw[EL given] (A) arc[start angle=180,end angle=0,radius=1.8];
        \draw[EL line] (A)--(X)--(B)--cycle;
        \draw[EL given] (X)--(H);
        \pic[EL given,angle radius=5.4pt] {right angle=A--X--B};
        \pic[EL given,angle radius=4.6pt] {right angle=B--H--X};
        \ELpoint[above right=1.3pt]{X}{X}
      \fi
      \ifnum\step=2
        \draw[EL given] (A)--(B) (X)--(H);
        \draw[EL line] (X)--(B)--++(\rise,1.2)--++(-1.2,\rise)--cycle;
        \filldraw[EL proof,fill=ELwash] (A)--(X)--++(-\rise,2.4)--++(-2.4,-\rise)--cycle;
        \ELpoint[above=5.5pt,xshift=1.2pt]{X}{X}
      \fi
      \ifnum\step=3
        \draw[EL line] (H)--(B)--++(0,3.6)--++(-1.2,0);
        \filldraw[EL proof,fill=ELwash] (A) rectangle (2.4,3.6);
      \fi
      \foreach \p in {A,H,B}{\ELpoint[EL base]{\p}{\p}}
    \end{scope}
  }
\end{tikzpicture}
\end{adjustbox}
\caption{The square on \(AX\) and the rectangle on \(AH\) have equal area. The same holds for the unshaded square on \(BX\) and the rectangle on \(HB\).}
\label{fig:first-squares}
\end{figure}

\Needspace{6\baselineskip}
\leannote{route}{\leandecl{chord_rectangles}. Scalar products replace similar triangles.}
\begin{proposition}[The squares on the chords]\label{st:2}
Join \(X\) to both ends of the diameter and draw a square on each chord.
The two squares divide the area of the square on \(AB\) in the same proportion
as \(H\) divides the diameter. In any great circle through \(A,B,X\),
\[
   AX^2=AB\cdot AH,\qquad BX^2=AB\cdot HB .
\]
\end{proposition}

\begin{proof}
Unless \(X\) is a pole, the angle \(AXB\) is right, for it lies in a semicircle
(Figure~\ref{fig:first-squares}). The perpendicular \(XH\) therefore cuts the triangle
into two others each similar to the whole, by Euclid.
Comparing the whole with the triangle at \(A\) gives the same ratio of \(AB\) to \(AX\)
as of \(AX\) to \(AH\). Thus the square on \(AX\) equals the rectangle with sides \(AB\)
and \(AH\), as in Euclid's lemma after XIII.13.\cite{Squares}
Exchanging \(A\) and \(B\) gives the other rectangle. At a pole one square vanishes
and the other is the square on the diameter.
\end{proof}

\Needspace{6\baselineskip}
\leannote{postulate}{\leandecl{IsTest}.}
\begin{postulate}[A test at \(B\)]\label{st:3}
A test answers yes or no and may face any point \(B\) of the sphere.
It answers yes at \(B\) and no at the opposite point \(A\), each with probability one.
For any other point \(X\), turning \(X\) about \(AB\) leaves the chance of yes unchanged. We call \(B\) the direction or pole of the test.

Write \(p(X,B)=f_B(t)\) for this chance at the reading \(t\). Thus \(0\le f_B(t)\le1\), with \(f_B(0)=0\) and \(f_B(1)=1\).
\end{postulate}
\Needspace{10\baselineskip}
\leannote{postulate}{\leandecl{FairChords}.}
\begin{postulate}[A fair choice between two ends]\label{st:4}
For a chord \(XY\), toss a fair coin once. Choose \(X\) on heads and \(Y\) on tails.
Given either end, the chance of yes is the same as if that end had been supplied directly. For a fixed test on one trial, changing the chord
while keeping its midpoint leaves the chance of yes unchanged.
\end{postulate}
\begin{modern}
For chords \(XY,CD\), equality of midpoints \(x+y=c+d\) is equivalent to equality of the two density matrices, \(\tfrac12(P_X+P_Y)=\tfrac12(P_C+P_D)\). For every \(B\) the postulate requires
\[
   \tfrac12\bigl(p(X,B)+p(Y,B)\bigr)
      =\tfrac12\bigl(p(C,B)+p(D,B)\bigr).
\]
Masanes and M\"uller represent any mixture by the weighted mean of its states.\cite{Mixtures}
\end{modern}

A fair coin gives both ends of a chord the same weight. Equal chances of yes for two chords with the same midpoint are an additional assumption.

In a circle two distinct chords can bisect each other only at the centre,
by Euclid.\cite{Circle} On the sphere a horizontal cut through the midpoint of an inclined chord gives a second chord even near the surface, as in Figure~\ref{fig:first-chords}.

\begin{figure}[!ht]
\centering
\begin{adjustbox}{max width=\linewidth}
\begin{tikzpicture}[
  x=59pt,y=59pt,
  chord/.style={focus,line width=1.16pt},
  section/.style={edge,line width=.68pt},
  centre/.style={circle,inner sep=0pt,minimum size=2.6pt,fill=black},
  midpoint/.style={centre,minimum size=3.85pt,draw=white,line width=.74pt},
  writing/.style={lab,inner sep=2.6pt},
  twin/.style={postaction={decorate},decoration={markings,
     mark=at position .5 with {\draw[edge,line width=.55pt]
       (-1.3pt,-2.15pt)--(-1.3pt,2.15pt) (1.3pt,-2.15pt)--(1.3pt,2.15pt);}}}]
\pgfmathsetmacro{\zX}{.32}
  \pgfmathsetmacro{\rX}{sqrt(1-\zX*\zX)}
  \pgfmathsetmacro{\zM}{(\zX-1)/2}
  \pgfmathsetmacro{\rM}{\rX/2}
  \pgfmathsetmacro{\rCut}{sqrt(1-\zM*\zM)}
  \pgfmathsetmacro{\halfCD}{sqrt(\rCut*\rCut-\rM*\rM)}
\pgfmathsetmacro{\el}{29}
  \pgfmathsetmacro{\limb}{asin(\zM*tan(\el)/\rCut)}
  \pgfmathsetmacro{\q}{atan(\halfCD/\rM)+\limb}
  \pgfmathsetmacro{\xm}{\rM*cos(\q)}
  \pgfmathsetmacro{\ym}{\rM*sin(\q)}
  \pgfmathsetmacro{\xc}{\xm-\halfCD*sin(\q)}
  \pgfmathsetmacro{\yc}{\ym+\halfCD*cos(\q)}
  \pgfmathsetmacro{\xd}{\xm+\halfCD*sin(\q)}
  \pgfmathsetmacro{\yd}{\ym-\halfCD*cos(\q)}
\begin{scope}
    \coordinate (A) at (0,-1);
    \coordinate (B) at (0,1);
    \coordinate (K) at (0,\zM);
    \coordinate (H) at (0,\zX);
    \coordinate (X) at (\rX,\zX);
    \coordinate (M) at (\rM,\zM);
    \draw[aux] (A) arc (-90:90:1);
    \draw[aux] (H)--(X) (K)--(\rCut,\zM);
    \draw[edge] (A)--(B);
    \draw[section] (K)--(M);
    \draw[chord] (A)--(X);
    \foreach \p/\r in {A/K,K/H}
      \draw[section] ($(\p)!.5!(\r)+(-2.2pt,0)$)--++(4.4pt,0);
    \pic[aux,angle radius=4.6pt] {right angle=B--H--X};
    \pic[aux,angle radius=4.6pt] {right angle=H--K--M};
    \foreach \p in {A,K,H,B}
      \node[centre,label={[writing]left:$\p$}] at (\p) {};
    \node[centre,label={[writing]22:$X$}] at (X) {};
    \node[midpoint,label={[writing]-61:$M$}] at (M) {};
  \end{scope}
\begin{scope}[shift={(2.77,0)}]
    \pgfmathsetmacro{\s}{sin(\el)}
    \pgfmathsetmacro{\c}{cos(\el)}
    \pgfmathsetmacro{\yk}{\zM*\c}
    \coordinate (A) at (0,-\c);
    \coordinate (B) at (0,\c);
    \coordinate (K) at (0,\yk);
    \coordinate (H) at (0,{\zX*\c});
    \coordinate (M) at (\xm,{\yk+\ym*\s});
    \coordinate (X) at ({2*\xm},{\zX*\c+2*\ym*\s});
    \coordinate (C) at (\xc,{\yk+\yc*\s});
    \coordinate (D) at (\xd,{\yk+\yd*\s});
    \draw[aux] (0,0) circle[radius=1] (A)--(B) (H)--(X);
    \draw[hidden,dash pattern=on 2.3pt off 2pt]
      ({\rCut*cos(\limb)},{\yk+\rCut*\s*sin(\limb)})
      arc[start angle=\limb,end angle={180-\limb},x radius=\rCut,y radius={\rCut*\s}];
    \draw[section] (K)--(M);
\draw[white,line width=2.45pt] ($(A)!.6!(X)$)--($(A)!.86!(X)$)
                                  ($(C)!.10!(D)$)--($(C)!.38!(D)$);
    \draw[chord] (A)--(X) (C)--(D);
\draw[white,line width=2.15pt]
      ({\rCut*cos(250)},{\yk+\rCut*\s*sin(250)})
      arc[start angle=250,end angle=295,x radius=\rCut,y radius={\rCut*\s}];
    \draw[section]
      ({-\rCut*cos(\limb)},{\yk+\rCut*\s*sin(\limb)})
      arc[start angle={180-\limb},end angle={360+\limb},x radius=\rCut,y radius={\rCut*\s}];
    \node[centre,label={[writing,yshift=.35pt]left:$A$}] at (A) {};
    \node[centre,label={[writing,yshift=-.8pt]left:$B$}] at (B) {};
    \node[centre,label={[writing,yshift=2pt]left:$H$}] at (H) {};
    \node[centre,label={[writing]left:$K$}] at (K) {};
    \node[centre,label={[writing,xshift=-1pt]153:$C$}] at (C) {};
    \node[centre,label={[writing]-30:$D$}] at (D) {};
    \node[centre,label={[writing,yshift=-1.1pt]-59:$X$}] at (X) {};
    \node[midpoint] at (M) {};
    \node[writing,anchor=west] at ($(M)+(2.2pt,3.9pt)$) {$M$};
  \end{scope}
\begin{scope}[shift={(5.54,0)}]
    \coordinate (K) at (0,0);
    \coordinate (M) at (\xm,\ym);
    \coordinate (C) at (\xc,\yc);
    \coordinate (D) at (\xd,\yd);
    \draw[section] (K) circle[radius=\rCut] (K)--(M);
    \draw[chord,twin] (C)--(M);
    \draw[chord,twin] (M)--(D);
    \pic[edge,line width=.52pt,angle radius=5.2pt] {right angle=C--M--K};
    \node[centre,label={[writing]222:$K$}] at (K) {};
    \node[centre,label={[writing]104:$C$}] at (C) {};
    \node[centre,label={[writing]-12:$D$}] at (D) {};
    \node[midpoint,label={[writing]42:$M$}] at (M) {};
  \end{scope}
\end{tikzpicture}
\end{adjustbox}
\caption{The horizontal cut through the midpoint \(M\) of \(AX\) bisects \(AH\) at \(K\). Its radius runs from \(K\) through \(M\) to the rim. Seen from above, \(KM\) bisects \(CD\) at right angles.}
\label{fig:first-chords}
\end{figure}
\leannote{route}{\leandecl{horizontal_chord}, \leandecl{midpoint_chance}, \leandecl{dyadic_chance}. The interval claim follows from the identity in Theorem~\ref{st:6}.}
\begin{lemma}[Bisecting a chord]\label{st:5}
Stand \(AB\) upright. A chord with end readings \(s,t\) shares its midpoint with a horizontal chord whose ends both read \((s+t)/2\). Thus under Postulates~\ref{st:3} and~\ref{st:4}, for \(0\le s,t\le 1\),
\[
     f_B\bigl((s+t)/2\bigr)=\tfrac12\bigl(f_B(s)+f_B(t)\bigr).
\]
After any number of bisections the reading and the chance lie in the same part of the scale. For integers \(m\ge1\) and \(0\le j<2^m\), \(f_B\) sends \([j/2^m,(j+1)/2^m]\) into itself.
\end{lemma}
\begin{proof}
Cut the sphere horizontally through the midpoint \(M\) of the chord. The cut is a circle with centre \(K\) on \(AB\), since its points have the same height and the same distance from the centre of the sphere. If \(M\ne K\), draw \(CD\) through \(M\) at right angles to \(KM\) (Figure~\ref{fig:first-chords}). Then \(M\) bisects \(CD\) by Euclid. If \(M=K\), take any diameter of the cut.

For an inclined chord the three horizontal planes through its ends and its midpoint divide it and the diameter in the same ratio, by Euclid. Thus \(K\) reads halfway between the two ends.\cite{Horizontal} For a horizontal chord all three readings agree, and for \(AB\) the cut passes through the centre.

By Postulate~\ref{st:3} the ends of \(CD\) give the same chance, which by Postulate~\ref{st:4} is the mean chance on the original chord. For the diameter this gives one half at the equator. Taking \(AX\) and \(BX\) in turn gives
\[
  f_B(t/2)=\tfrac12 f_B(t),\qquad
  f_B\bigl((1+t)/2\bigr)=\tfrac12\bigl(1+f_B(t)\bigr).
\]
At either pole the formula for the chord that shrinks to a point follows from Postulate~\ref{st:3}.

Suppose every reading in \([a,b]\) has its chance in \([a,b]\), as holds for the whole scale. Move the interval halfway towards \(A\). For any reading \(s\) in \([a/2,b/2]\), doubling gives \(2s\) in \([a,b]\), so \(f_B(s)=f_B(2s)/2\) lies in the new interval too. The second equality does the same towards \(B\), giving \([(1+a)/2,(1+b)/2]\). These two moves give the halves, then the quarters, and so on, endpoints included.
\end{proof}

\Needspace{17\baselineskip}
\leannote{route}{\leandecl{test_iff}, \leandecl{FairCoin.two_chances}. The supremum of the absolute error is at most half itself.}
\begin{theorem}[The two chances]\label{st:6}
Postulates~\ref{st:3} and~\ref{st:4} determine both chances uniquely. The parts of the diameter cut off by \(H\) give the two chances, as do the squares on the chords,
\[
   p(X,B)=\frac{AH}{AB}=\frac{AX^2}{AB^2},\qquad
   1-p(X,B)=\frac{HB}{AB}=\frac{BX^2}{AB^2}.
\]
\end{theorem}
\begin{modern}
This is the Born rule for a projective test on a pure qubit (compare Baez, Bokor, and Boyle).\cite{Triple} In the basis \(\ket B,\ket A\), the transition probability from \(X\) to \(B\) is the squared modulus of the inner product of their unit representatives. With \(\theta\) the angle between \(x\) and \(b\),
\[
 \begin{aligned}
  p(X,B)&=\Tr(P_XP_B)=|\braket BX|^2=\cos^2(\theta/2)=\frac{1+x\cdot b}{2},\\
  1-p(X,B)&=\Tr(P_XP_A)=|\braket AX|^2=\sin^2(\theta/2)=\frac{1-x\cdot b}{2}.
 \end{aligned}
\]
In units of the radius, \(AH\) is one plus the signed height \(x\cdot b\) of \(X\) from the centre \(O\) towards \(B\), while \(AB\) is two. Opposite poles represent orthogonal states, so \(P_A=P_B^\perp=I-P_B\).
\end{modern}

\begin{proof}
If chance and reading differed, Euclid's bisection would give an \(m\) with \(2^{-m}\) less than their difference. Lemma~\ref{st:5} keeps both in one part of length \(2^{-m}\). Thus they agree, without assuming continuity. This is Jensen's bounded midpoint theorem on the diameter.\cite{Jensen}

Conversely the reading is fixed by turns about \(AB\) and gives certainty at the poles. Its mean at the ends of a chord is the reading of the midpoint, so Postulate~\ref{st:4} holds too. Proposition~\ref{st:2} gives the two area ratios.
\end{proof}

\Needspace{6\baselineskip}
\leannote{formal}{\leandecl{ruler}.}
\begin{construction}[A test with a ruler]\label{st:7}
For each test choose a fresh random mark uniformly by length along \(AB\) and answer yes if it falls on \(AH\).
Exchanging the chosen point and the yes pole leaves both chances unchanged.
\end{construction}
\begin{proof}
The mark gives yes up to and including \(H\). The remaining length \(HB\) gives no,
as in the model of Aerts and Sassoli de Bianchi, where an elastic breaks at a uniformly random point.\cite{Aerts}
Exchanging the points preserves the length of the chord \(BX\), whose square
determines the chance of no by Theorem~\ref{st:6}.
\end{proof}
\clearpage
\section{Five edges on one semicircle}\label{sec:edges}

Inscribe the five convex regular solids in the same sphere. Choose one end of an
edge and aim the test at the other, here \(A\) for the tetrahedron and \(B\) for the other four. By Theorem~\ref{st:6} the longer the edge,
the greater the chance of no. Euclid
compares all five edge lengths in a single figure, and for the first three
he needs only two points of the scale.\cite{Edges}

\Needspace{6\baselineskip}
\leannote{route}{\leandecl{first_edges}. Coordinates give the three lengths.\par\vskip 14.023pt\hbox to \marginparwidth{\hfil\color{black}\begin{minipage}{\marginparwidth}\centering
\begin{tikzpicture}[EL,x=1pt,y=1pt,tag/.style={font=\fontsize{8.5}{9}\selectfont,inner sep=.5pt,outer sep=0pt}]
\coordinate (p0) at (-24.4520,-10.6745);
\coordinate (p1) at (18.2147,19.4954);
\coordinate (p2) at (-11.3072,15.9908);
\coordinate (p3) at (17.5444,-24.8116);
\draw[black!43,line width=.37pt,dash pattern=on 1.45pt off 1.3pt] (p2)--(p3);
\draw[black!76,line width=.6pt] (p0)--(p2) (p0)--(p3) (p1)--(p2) (p1)--(p3);
\draw[ELcarbon,line width=1.23pt] (p0)--(p1);
\fill[ELcarbon] (p0) circle[radius=1.17pt];
\node[tag] at ($(p0)+(-6.232,-2.721)$) {$A$};
\fill[ELcarbon] (p1) circle[radius=1.17pt];
\node[tag] at ($(p1)+(4.642,4.969)$) {$F$};
\end{tikzpicture}\par\vspace{.55pt}
{\footnotesize Tetrahedron\par}
\vspace{15.4pt}
\begin{tikzpicture}[EL,x=1pt,y=1pt,tag/.style={font=\fontsize{8.5}{9}\selectfont,inner sep=.5pt,outer sep=0pt}]
\coordinate (p0) at (-26.0691,5.9309);
\coordinate (p1) at (26.0691,-5.9309);
\coordinate (p2) at (5.9309,-26.0691);
\coordinate (p3) at (-5.9309,26.0691);
\coordinate (p4) at (17.5848,17.5848);
\coordinate (p5) at (-17.5848,-17.5848);
\draw[black!43,line width=.37pt,dash pattern=on 1.45pt off 1.3pt] (p1)--(p3) (p1)--(p5) (p3)--(p5);
\draw[black!76,line width=.6pt] (p0)--(p3) (p0)--(p4) (p0)--(p5) (p1)--(p2) (p1)--(p4) (p2)--(p4) (p2)--(p5) (p3)--(p4);
\draw[ELcarbon,line width=1.23pt] (p0)--(p2);
\fill[ELcarbon] (p0) circle[radius=1.17pt];
\node[tag] at ($(p0)+(-6.631,1.508)$) {$E$};
\fill[ELcarbon] (p2) circle[radius=1.17pt];
\node[tag] at ($(p2)+(1.508,-6.631)$) {$B$};
\end{tikzpicture}\par\vspace{.55pt}
{\footnotesize Octahedron\par}
\vspace{15.4pt}
\begin{tikzpicture}[EL,x=1pt,y=1pt,tag/.style={font=\fontsize{8.5}{9}\selectfont,inner sep=.5pt,outer sep=0pt}]
\coordinate (p0) at (1.3435,8.2802);
\coordinate (p1) at (20.6780,-19.0630);
\coordinate (p2) at (9.6852,30.3980);
\coordinate (p3) at (29.0197,3.0548);
\coordinate (p4) at (-29.0197,-3.0548);
\coordinate (p5) at (-9.6852,-30.3980);
\coordinate (p6) at (-20.6780,19.0630);
\coordinate (p7) at (-1.3435,-8.2802);
\draw[black!43,line width=.37pt,dash pattern=on 1.45pt off 1.3pt] (p3)--(p7) (p5)--(p7) (p6)--(p7);
\draw[black!76,line width=.6pt] (p0)--(p2) (p0)--(p4) (p1)--(p3) (p1)--(p5) (p2)--(p3) (p2)--(p6) (p4)--(p5) (p4)--(p6);
\draw[ELcarbon,line width=1.23pt] (p0)--(p1);
\fill[ELcarbon] (p0) circle[radius=1.17pt];
\node[tag] at ($(p0)+(-3.300,6.100)$) {$F$};
\fill[ELcarbon] (p1) circle[radius=1.17pt];
\node[tag] at ($(p1)+(5.000,-4.609)$) {$B$};
\end{tikzpicture}\par\vspace{.55pt}
{\footnotesize Cube\par}
\end{minipage}
 \unskip\hfil}}
\begin{construction}[The first three edges]\label{st:8}
Bisect the diameter $AB$ at $C$ and cut it again at $D$ so that $AD=2DB$.
Draw the perpendiculars at $C$ and $D$ to meet the semicircle at
$E$ and $F$ respectively, and join $E$ to $B$ and $F$ to both ends
of the diameter. In Figure~\ref{fig:edges-first} the chord $AF$ gives
the edge length of the tetrahedron, $BE$ that of the octahedron and $BF$ that
of the cube.
\end{construction}
\begin{figure}[htbp]\centering
\begin{adjustbox}{max width=\linewidth}
\begin{tikzpicture}[x=2.02cm,y=2.02cm]
  \foreach \offset/\apex/\foot/\pole in {0/F/D/A,2.33/E/C/B,4.66/F/D/B}{
    \begin{scope}[shift={(\offset,0)}]
      \coordinate (A) at (-1,0);
      \coordinate (B) at (1,0);
      \coordinate (C) at (0,0);
      \coordinate (D) at (1/3,0);
      \coordinate (E) at (0,1);
      \coordinate (F) at (1/3,{sqrt(8)/3});
      \draw[edge] (A) arc (180:0:1) -- cycle;
      \draw[aux] (\apex)--(\foot);
      \draw[aux] (\foot) ++(0,.073)--++(.073,0)--++(0,-.073);
      \draw[focus] (\apex)--(\pole)--(\foot);
      \mydot[below]{A}{A} \mydot[below]{B}{B}
      \mydot[below]{C}{C} \mydot[below]{D}{D}
      \mydot[above]{\apex}{\apex}
    \end{scope}
  }
\end{tikzpicture}
\end{adjustbox}
\caption{For the tetrahedron the test faces $A$ and the chance of no is $AD/AB$, the square of $AF/AB$. For the octahedron and the cube the test faces $B$, giving $CB/AB$ and $DB/AB$ respectively.}
\label{fig:edges-first}
\end{figure}

\begin{proof}
In the received Greek text of Euclid, the square on the
diameter takes six equal parts. The square on an edge of the pyramid,
the regular tetrahedron, then takes four parts, that of the octahedron
three and that of the cube two.\cite{Greek} Since $AD$, $CB$ and $DB$ take these
same fractions of $AB$, Proposition~\ref{st:2} gives the required squares on
$AF$, $BE$ and $BF$.
\end{proof}

\Needspace{6\baselineskip}
\leannote{route}{\leandecl{last_edges}, \leandecl{face_side}. The two lengths come from squared distances.}
\begin{construction}[The last two edges]\label{st:9}
At $A$ erect $AG$ equal and perpendicular to $AB$, on the side of
the semicircle. From the point $H$ where $GC$ cuts the arc drop $HK$
perpendicular to $AB$, and on the other side of $C$ make $CL$ equal
to $CK$. The perpendicular at $L$ meets the arc at $M$, giving the
edge length $MB$ of the icosahedron in Figure~\ref{fig:edges-pentagon}.

For the dodecahedron return to the edge $FB$ of the cube and cut it
at $N$ in extreme and mean ratio (the golden section), as in Euclid.\cite{MeanRatio}
The greater part $NB$, chosen so that $FB/NB=NB/NF$, gives the edge
length of the dodecahedron.
\end{construction}
\begin{figure}[htbp]\centering
\begin{minipage}[b]{\linewidth}\centering
\begin{adjustbox}{max width=\linewidth}
\begin{tikzpicture}[x=2.37cm,y=2.37cm,
    single/.style={postaction={decorate},decoration={markings,
      mark=at position .62 with {\draw[edge] (0,-2.2pt)--(0,2.2pt);}}},
    doublemark/.style={postaction={decorate},decoration={markings,
      mark=at position .5 with {\draw[edge] (-1.2pt,-1.6pt)--(-1.2pt,1.6pt)
        (1.2pt,-1.6pt)--(1.2pt,1.6pt);}}}]
  \coordinate (A) at (-1,0);
  \coordinate (B) at (1,0);
  \coordinate (C) at (0,0);
  \coordinate (G) at (-1,2);
  \coordinate (H) at ({-1/sqrt(5)},{2/sqrt(5)});
  \coordinate (K) at (H|-A);
  \coordinate (D) at (1/3,0);
  \coordinate (L) at ({1/sqrt(5)},0);
  \coordinate (M) at ({1/sqrt(5)},{2/sqrt(5)});
  \draw[edge] (A) arc (180:0:1);
  \draw[edge] (A)--(G)--(C) (H)--(K);
  \draw[edge,doublemark] (A)--(K);
  \draw[edge,single] (K)--(L);
  \draw[edge,single] (L)--(M);
  \draw[edge,doublemark] (L)--(B);
  \draw[focus] (M)--(B);
  \foreach \foot in {A,K,L}
    \draw[aux] (\foot) ++(0,.06)--++(.06,0)--++(0,-.06);
  \mydot[below]{A}{A} \mydot[below]{B}{B} \mydot[below]{C}{C}
  \mydot[above]{G}{G} \mydot[above left,xshift=-3pt]{H}{H}
  \mydot[below]{K}{K} \mydot[below,xshift=-2pt]{D}{D}
  \mydot[below,xshift=1.5pt]{L}{L}
  \mydot[above right]{M}{M}
  \begin{scope}[shift={(2.32,1)}]
    \pgfmathsetmacro{\rad}{2/sqrt(5)}
    \coordinate (O) at (0,0);
    \coordinate (U) at (54:\rad);
    \coordinate (V) at (-18:\rad);
    \coordinate (T) at (18:\rad);
    \draw[aux] (O) circle[radius=\rad];
    \draw[edge] (U)--(126:\rad)--(198:\rad)--(270:\rad)--(V);
    \draw[edge,single] (O)--(U);
    \draw[edge,doublemark] (U)--(T);
    \draw[focus] (U)--(V);
    \mydot[below left]{O}{O} \mydot[above right]{U}{U}
    \mydot[right]{T}{T} \mydot[right]{V}{V}
  \end{scope}
\end{tikzpicture}
\end{adjustbox}
\caption{The circle of radius $KL$ drawn to the same scale. Bisecting the
short arc $UV$ at $T$ gives a decagon side $UT$ equal to $LB$.
The pentagon side $UV$ equals $MB$.}
\label{fig:edges-pentagon}
\end{minipage}\SolidAtCaption{\begin{minipage}[b]{\marginparwidth}\centering
  \begin{tikzpicture}[EL,x=1pt,y=1pt,tag/.style={font=\fontsize{8.5}{9}\selectfont,inner sep=.45pt,outer sep=0pt}]
\coordinate (p0) at (13.2229,16.4107);
\coordinate (p1) at (-22.6011,-35.3146);
\coordinate (p2) at (22.6011,35.3146);
\coordinate (p4) at (41.0375,-3.3466);
\coordinate (p5) at (-18.8971,35.3146);
\coordinate (p6) at (18.8971,-35.3146);
\coordinate (p7) at (-41.0375,3.3466);
\coordinate (p8) at (10.9337,-27.2405);
\coordinate (p10) at (-26.1079,-3.3466);
\fill[black!5] (p2)--(p5)--(p10)--(p8)--(p4)--cycle;
\draw[black!49,line width=.46pt] (p1)--(p8) (p1)--(p10) (p6)--(p8) (p7)--(p10);
\draw[black!75,line width=.60pt] (p1)--(p6) (p1)--(p7) (p4)--(p6) (p5)--(p7);
\draw[black!62,line width=.50pt] (p0)--(p2) (p0)--(p4) (p0)--(p5) (p0)--(p8) (p0)--(p10);
\draw[ELcarbon,line width=.89pt] (p2)--(p5)--(p10)--(p8)--(p4)--cycle;
\draw[ELcarbon,line width=1.35pt] (p2)--(p4);
\fill[ELcarbon] (p2) circle[radius=1.12pt] (p5) circle[radius=1.12pt] (p10) circle[radius=1.12pt] (p8) circle[radius=1.12pt] (p4) circle[radius=1.12pt];
\fill[ELcarbon] (p0) circle[radius=1.25pt];
\node[tag] at ($(p2)+(4.6,4.5)$) {$U$};
\node[tag] at ($(p4)+(6,-1.5)$) {$V$};
\end{tikzpicture}
 \par\vspace{.6pt}
  {\footnotesize Icosahedron\par}
  \end{minipage}}
\end{figure}

\Needspace{6\baselineskip}
\begin{proof}
The five neighbours of a vertex of the icosahedron form a regular
pentagon. Euclid finds that the
square on $AB$ is five times the square on the radius of their circle,
and that removing one such radius from $AB$ leaves two sides of the
regular decagon inscribed in the circle.\cite{Decagon}

Since $GA$ is twice $AC$, the similar triangles $GAC$ and $HKC$ give
$HK=2KC$, whence $CB^2=CH^2=CK^2+HK^2=5CK^2$. Doubling $CB$ and $CK$ gives
$AB$ and $KL$, so $KL$ is the radius sought. The equal lengths $AK$
and $LB$ left at the two ends of the diameter are therefore sides of
the decagon.

By symmetry $ML$ equals $HK$ and hence $KL$, so one leg of the right
triangle $MLB$ equals
the radius $OU$ and the other the decagon side $UT$. A radius is also
a side of the inscribed regular hexagon, by Euclid.
The squares on a hexagon side and a decagon side in the same circle
together make the square on a pentagon side, by Euclid.\cite{Pentagon}
Thus $MB$ equals $UV$, an edge of the icosahedron.

In the dodecahedron Euclid
makes each of the twelve edges of the cube a diagonal of a pentagonal
face. The side of that face equals the greater part of the diagonal
cut in extreme and mean ratio, so $FW=BW=BN$ in
Figure~\ref{fig:edges-last}.\cite{Faces}
\end{proof}

\Needspace{9\baselineskip}
\leannote{route}{\leandecl{Diagram.projection}, \leandecl{face_side}. Coordinates give the ratios of the parallel cuts.}
\enlargethispage{.75\baselineskip}\begin{construction}[One more perpendicular]\label{st:10}
Since $N$ lies inside the semicircle, Proposition~\ref{st:2} does not give
the square on $NB$. To read it on the diameter, add to Euclid's figure the
perpendicular from $N$ to $DB$, meeting it at $P$. The length cut
off at the $D$ end satisfies
\[
  \frac{DP}{DB}=\frac{NF}{BF}=\frac{NB^2}{BF^2},
  \qquad \frac{DP}{AB}=\frac{NB^2}{AB^2}.
\]

The chosen point is the vertex \(W\) of the pentagon in Figure~\ref{fig:edges-last}. The interior point \(N\) gives the length \(BN=BW\).
\end{construction}
\vspace{-.9\baselineskip}\begin{figure}[htbp]\centering
\begin{minipage}[b]{\linewidth}\centering
\begin{adjustbox}{max width=\linewidth}
\begin{tikzpicture}[EL,x=3.55cm,y=3.55cm,
    same length/.style={postaction={decorate},decoration={markings,
       mark=at position .5 with {\draw[EL line] (0,-3pt)--(0,3pt);}}}]
  \begin{scope}[shift={(-2.01,.45)}]
    \pgfmathsetmacro{\rad}{1/(sqrt(3)*cos(18))}
    \coordinate (F) at (162:\rad);
    \coordinate (B) at (18:\rad);
    \coordinate (W) at (90:\rad);
    \coordinate (N) at ($(B)!{(sqrt(5)-1)/2}!(F)$);
    \draw[EL line] (W)--(F)--(234:\rad)--(306:\rad)--(B) (F)--(N);
    \draw[EL proof,same length] (W)--(B);
    \draw[EL proof,same length] (B)--(N);
    \ELpoint[left]{F}{F} \ELpoint[right]{B}{B}
    \ELpoint[above]{W}{W} \ELpoint[below]{N}{N}
  \end{scope}
  \coordinate (A) at (-1,0);
  \coordinate (B) at (1,0);
  \coordinate (C) at (0,0);
  \coordinate (D) at (1/3,0);
  \coordinate (F) at (1/3,{sqrt(8)/3});
  \coordinate (N) at ($(B)!{(sqrt(5)-1)/2}!(F)$);
  \coordinate (P) at (N|-B);
  \draw[EL line] (A) arc (180:0:1) -- cycle;
  \draw[EL given] (A)--(F)--(D) (N)--(P);
  \draw[EL line,same length] (N)--(B);
  \foreach \foot in {D,P}
    \draw[EL given] (\foot) ++(0,.045)--++(.045,0)--++(0,-.045);
  \draw[EL proof] (F)--(N) (D)--(P);
  \foreach \p in {A,C,D,P,B}{\ELpoint[EL base]{\p}{\p}}
  \ELpoint[above=1pt]{F}{F}
  \ELpoint[above right=1pt]{N}{N}
\end{tikzpicture}
\end{adjustbox}
\caption{The side \(BW\) of the pentagon equals \(BN\). The shorter part \(FN\) of the diagonal projects to \(DP\), so \(DP/AB\) gives the chance of no when \(W\) is chosen and the test faces \(B\).}
\label{fig:edges-last}
\end{minipage}\SolidAtCaption{\begin{minipage}[b]{\marginparwidth}\centering
  \begin{tikzpicture}[EL,x=1pt,y=1pt,tag/.style={font=\fontsize{8.5}{9}\selectfont,inner sep=.45pt,outer sep=0pt}]
\coordinate (p0) at (0.0000,-0.0000);
\coordinate (p1) at (14.9865,-36.6525);
\coordinate (p2) at (24.2487,31.3050);
\coordinate (p3) at (39.2352,-5.3475);
\coordinate (p4) at (-39.2352,5.3475);
\coordinate (p5) at (-24.2487,-31.3050);
\coordinate (p6) at (-14.9865,36.6525);
\coordinate (p8) at (-24.2487,-14.0000);
\coordinate (p9) at (-14.9865,-36.6525);
\coordinate (p10) at (14.9865,36.6525);
\coordinate (p12) at (-0.0000,28.0000);
\coordinate (p13) at (-24.2487,31.3050);
\coordinate (p14) at (24.2487,-31.3050);
\coordinate (p16) at (24.2487,-14.0000);
\coordinate (p17) at (39.2352,5.3475);
\coordinate (p18) at (-39.2352,-5.3475);
\fill[black!5] (p0)--(p8)--(p9)--(p1)--(p16)--cycle;
\draw[black!49,line width=.46pt] (p0)--(p12) (p2)--(p12) (p4)--(p8) (p12)--(p13) (p16)--(p17);
\draw[black!75,line width=.60pt] (p1)--(p14) (p2)--(p10) (p2)--(p17) (p3)--(p14) (p3)--(p17) (p4)--(p13) (p4)--(p18) (p5)--(p9) (p5)--(p18) (p6)--(p10) (p6)--(p13);
\draw[ELcarbon,line width=.89pt] (p0)--(p8)--(p9)--(p1)--(p16)--cycle;
\draw[ELcarbon,line width=1.35pt] (p0)--(p16);
\draw[ELcarbon,line width=.73pt] (p8)--(p16);
\fill[ELcarbon] (p0) circle[radius=1.12pt] (p8) circle[radius=1.12pt] (p9) circle[radius=1.12pt] (p1) circle[radius=1.12pt] (p16) circle[radius=1.12pt];
\node[tag] at ($(p0)+(6.7,3.7)$) {$W$};
\node[tag] at ($(p8)+(2.8,7.6)$) {$F$};
\node[tag] at ($(p16)+(-2.8,7.6)$) {$B$};
\end{tikzpicture}
 \par\vspace{.6pt}
  {\footnotesize Dodecahedron\par}
  \end{minipage}}
\end{figure}\vspace{-.9\baselineskip}

\begin{proof}
Since $NP$ is parallel to $FD$, it cuts $DB$ in the same proportion
as $FB$, by Euclid.\cite{Parallel} The choice of $N$ gives
$NF\cdot BF=NB^2$, so the fraction of $DB$ cut off by $DP$ is
$NB^2/BF^2$. Multiplication by $DB/AB=BF^2/AB^2$ gives the corresponding
fraction of the full diameter.
\end{proof}

\Needspace{19\baselineskip}
\leannote{route}{\leandecl{first_comparison}, \leandecl{edge_reading}. Bounds on \(\sqrt5\) replace the comparison of golden sections.}
\begin{theorem}[The first comparison]\label{st:11}
Choose one end of an edge and test at the other. The chance of no is the square of the edge length measured in diameters. These chances decrease in Euclid's order of construction, for the parts of $AB$ satisfy
\[
  AD>CB>DB>LB>DP.
\]
\end{theorem}
\[
\setlength{\arraycolsep}{9pt}
\begin{array}{@{}lccc@{}}
 \toprule
 \text{Solid}&\text{Edge}&\text{Fraction of the diameter}&\text{Chance of no}\\
 \midrule
 \text{Tetrahedron}&AF& AD/AB&2/3\\
 \text{Octahedron}&BE& CB/AB&1/2\\
 \text{Cube}&BF& DB/AB&1/3\\
 \text{Icosahedron}&MB& LB/AB&(5-\sqrt5)/10\\
 \text{Dodecahedron}&BW=BN& DP/AB&(3-\sqrt5)/6\\
 \bottomrule
\end{array}
\]
\begin{modern}
For neighbours \(X,Y\), the chance of no is the complement of their transition probability,
\[
 r=\Tr(P_X P_Y^\perp)=1-|\braket YX|^2=\frac{XY^2}{AB^2}.
\]
\end{modern}

\begin{proof}
When $F$ is chosen, Theorem~\ref{st:6} gives $AD/AB$ for the chance of no if
the test faces $A$, and $DB/AB$ if it faces $B$. A no for the
tetrahedron is therefore as likely as a yes for the cube. The chords
$BE$ and $BM$ give $CB/AB$ and $LB/AB$ in the same way. For the
dodecahedron the chord is $BW$, whose square by Construction~\ref{st:10} is
$NB^2=AB\cdot DP$.

The first three lengths are in order by the choice of $C$ and $D$.
Since $CB$ is three times $CD$, while $CB^2=5CL^2$, the point $L$
lies farther from $C$ than $D$ does. This shortens $DB$ to $LB$
and lengthens $AD$ to $AL$.

To compare the last two edges Euclid cuts
$AL$ and $FB$ in the same ratio. Even $AD$ exceeds $FB$, for
$AD=2DB$ while $FB^2=AB\cdot DB=3DB^2$. Thus $AL>FB$. Now $AL$ consists of the decagon
side $AK$ and the hexagon side $KL$ in the same circle, so by
Euclid it is cut at $K$ in extreme and mean ratio
with $KL$ the greater part.\cite{Longer} In every such cut the greater part takes
the same fraction $u$ of the whole, since $u^2=1-u$ has only one
positive root. Thus $KL=u\,AL>u\,FB=NB$, and $MB>ML=KL$ gives $MB^2>NB^2$,
or $LB>DP$.

Finally $CL=CB/\sqrt5$ gives $LB/AB=(1-1/\sqrt5)/2$, and the root
$u=(\sqrt5-1)/2$ gives $DP/AB=u^2\,DB/AB=u^2/3$.
\end{proof}
 \Needspace{14\baselineskip}
\section{One toss for several copies}\label{sec:copies}

We learn about the point only from the answers, one test per copy.
To supply two copies of the same end of a chord, the source tosses the fair coin of
Postulate~\ref{st:4} only once.

\Needspace{23\baselineskip}
\leannote{postulate}{\leandecl{prob}, \leandecl{prob_orient}.}
\begin{postulate}[The point stays fixed]\label{st:12}
A source \(S\) chooses one point \(X\) in secret and supplies \(k\ge1\) copies of it for separate tests whose directions may differ but are fixed in advance. Given \(X\), the tests answer independently, as in Construction~\ref{st:7} when the marks are drawn independently of one another and of \(X\). For these directions the \(k\) answers in order form the \emph{record}. Write \(q_k(S,B)\) for the chance that all \(k\) tests answer yes when each faces \(B\).
\end{postulate}

\Needspace{6\baselineskip}
\begin{example}[Two diameters with the same midpoint]\label{st:13}
Let one fair coin choose between the poles \(A,B\) and another between
the ends \(C,D\) of an equatorial diameter, as in
Figure~\ref{fig:copies}. Whichever way a single test faces, the chance of
yes is half with either coin. With two tests at \(B\), the chance that
both answer yes is half for the first coin and a quarter for the second.
\end{example}
\begin{proof}
A fair choice between the poles of the test gives an even chance of yes. Since all diameters have the same midpoint \(O\), Postulate~\ref{st:4} gives that chance on every diameter.

With both tests at \(B\), a first yes from the poles tells which pole was chosen and makes the next yes certain. With the other coin, \(C\) and \(D\) both project to \(O\), so the tests both answer yes exactly when their independent marks fall in \(AO\), a chance of half of a half.
\end{proof}

\medskip
\noindent
\begin{minipage}[c]{.58\linewidth}
Now let the coin choose an end of any chord \(XY\) for a test at \(B\). The ends have feet \(S,T\) and the midpoint \(U\) projects to the midpoint \(M\) of the chord's shadow \(ST\), its orthogonal projection on the diameter. With \(AB\) as unit, the readings are \(s=AS\) and \(t=AT\). The chance of yes in one test is the mean of \(s\) and \(t\). Two tests at \(B\) answer independently given the chosen end, so the chance that both answer yes is \(q_2=(s^2+t^2)/2\).

\smallskip
Below the squares lay \(t,s\) end to end. The join lies under \(T\) and the middle dot under \(M\). Half the whole is \(AM\), and the join is \(|s-t|/2=MT\) from the dot. By Euclid the mean of the squares on the parts is the sum of the squares on \(AM\) and \(MT\).\cite{TwoSquares}
\end{minipage}\hfill
\begin{minipage}[c]{.39\linewidth}\centering
\begin{tikzpicture}[EL,x=139pt,y=139pt]
  \def\ls{.10}\def\lt{.74}
  \pgfmathsetmacro{\lm}{(\ls+\lt)/2}
  \pgfmathsetmacro{\lh}{(\lt-\ls)/2}
  \coordinate (A) at (0,0);
  \coordinate (B) at (1,0);
  \coordinate (X) at (\ls,{sqrt(\ls*(1-\ls))});
  \coordinate (Y) at (\lt,{sqrt(\lt*(1-\lt))});
  \coordinate (U) at ($(X)!.5!(Y)$);
  \coordinate (S) at (A-|X);
  \coordinate (M) at (A-|U);
  \coordinate (T) at (A-|Y);
  \fill[black!3] (A) rectangle (\lm,-\lm);
  \fill[ELwash] (M) rectangle (\lt,-\lh);
  \draw[EL line] (A) arc[start angle=180,end angle=0,radius=.5]
                 (A)--(0,-\lm)--(\lm,-\lm)--(M);
  \draw[EL proof,line width=.83pt] (M)--(\lm,-\lh)--(\lt,-\lh)--(T);
  \foreach \u/\f in {X/S,U/M,Y/T}{
    \draw[EL given] (\u)--(\f);
    \draw[EL given] (\f) ++(0,4pt)--++(4pt,0)--++(0,-4pt);}
  \draw[EL line] (A)--(B);
  \draw[EL line,line width=.94pt] (X)--(Y);
  \draw[EL proof] (S)--(T);
  \foreach \p/\q in {S/M,M/T}
    \draw[EL proof,line width=.77pt] ($(\p)!.5!(\q)$) ++(-.8pt,-3pt)--++(1.6pt,6pt);
  \ELpoint[left=.65pt]{A}{A}
  \ELpoint[right=.65pt]{B}{B}
  \ELpoint[above left]{X}{X}
  \ELpoint[above right]{Y}{Y}
  \ELpoint[above=1.1pt]{U}{U}
  \foreach \p in {S,M,T}{
    \ELpoint[above left=.8pt]{\p}{\p}}
  \node[EL letter] at ({\lm/2},{-\lm/2}) {$q_1^2$};
  \node[EL letter,text=ELstrong] at ({\lm+\lh/2},{-\lh/2}) {$q_2-q_1^2$};
  \begin{scope}[shift={(0,-.545)}]
    \draw[EL line] (0,0)--node[EL letter,below=1pt] {$t$} (\lt,0)--node[EL letter,below=1pt] {$s$} ({2*\lm},0);
    \foreach \d in {0,\lt,2*\lm}
      \draw[EL line] ({\d},-.019)--({\d},.019);
    \draw[EL proof] (\lm,0)--node[EL letter,above=.5pt] {$MT$} (\lt,0);
    \path (0,0)--node[EL letter,above=.5pt] {$AM$} (\lm,0);
    \fill (\lm,0) circle (1.8pt);
  \end{scope}
\end{tikzpicture}\end{minipage}
\par\medskip
\noindent
If the parts are equal or one vanishes, the equality holds at once. The two squares in the drawing therefore have total area \(q_2\), and
\[
 q_1=AM=\frac{s+t}{2},\qquad
 q_2-q_1^2=MT^2=\left(\frac{s-t}{2}\right)^2.
\]
The chance of yes in a single test locates the midpoint of the chord's shadow. The chance that both tests answer yes then gives its length, \(ST=2\sqrt{q_2-q_1^2}\).

\begin{modern}
For one draw from the source \(S\), the average state (density matrix) of the \(k\) copies is \(\rho_k(S)=\E_{X\sim S}\bigl[P_X^{\otimes k}\bigr]\). Drawing afresh for each copy would give \(\rho_1(S)^{\otimes k}\). The trace against the product effect gives the chance of \(k\) yes answers at \(B\), as in Roy and Scott.\cite{RoyScott}
\[
 q_k(S,B)=\Tr\bigl(\rho_k(S)P_B^{\otimes k}\bigr)
   =\E_{X\sim S}\bigl[p(X,B)^k\bigr]
   =\E_{X\sim S}|\braket{B}{X}|^{2k}.
\]
\end{modern}

\begin{figure}[htbp]
\centering
\begin{adjustbox}{max width=\linewidth}
\begin{tikzpicture}[
  x=1pt,y=1pt,line cap=round,line join=round,
  copies guide/.style={draw=black!58,line width=.45pt},
  copies line/.style={draw=black,line width=.68pt},
  copies length/.style={draw=black,line width=1.55pt},
  copies letter/.style={font=\small,inner sep=0pt,outer sep=0pt,text=black}
]
\def\copiesRadius{48}
  \def\copiesStep{147}
  \def\copiesAngle{65}
  \pgfmathsetmacro{\copiesFoot}{\copiesRadius*cos(\copiesAngle)}
  \newcommand{\copiesAxis}[1]{\draw[copies line] (A)--(B);
    \draw[copies length] (A)--(#1);
    \fill (A) circle[radius=1.08pt] (B) circle[radius=1.08pt];
    \fill (#1) circle[radius=1.88pt];
    \node[copies letter,left=3.4pt] at (A) {$A$};
    \node[copies letter,right=3.4pt] at (B) {$B$};
  }
  \begin{scope}
    \coordinate (O) at (0,0);
    \coordinate (A) at (-\copiesRadius,0);
    \coordinate (B) at ( \copiesRadius,0);
    \coordinate (C) at (0, \copiesRadius);
    \coordinate (D) at (0,-\copiesRadius);
    \draw[copies guide] (O) circle[radius=\copiesRadius pt];
    \draw[copies line] (C)--(D);
    \draw[copies guide] (0,5.5)--(5.5,5.5)--(5.5,0);
    \copiesAxis{O}
    \fill (C) circle[radius=1.08pt] (D) circle[radius=1.08pt];
    \node[copies letter,above=3.7pt] at (C) {$C$};
    \node[copies letter,below=3.7pt] at (D) {$D$};
    \node[copies letter,above left=3.5pt] at (O) {$O$};
  \end{scope}
  \begin{scope}[xshift=\copiesStep pt]
    \coordinate (A) at (-\copiesRadius,0);
    \coordinate (B) at ( \copiesRadius,0);
    \coordinate (X) at (\copiesAngle:\copiesRadius pt);
    \coordinate (H) at (X|-B);
    \draw[copies guide] (0,0) circle[radius=\copiesRadius pt];
    \draw[copies line,line width=.96pt] (X)
      arc[start angle=\copiesAngle,end angle=360-\copiesAngle,radius=\copiesRadius pt];
    \draw[copies guide] (B)--(X)--($(X)!2!(H)$)
      (H)++(0,5.5)--++(5.5,0)--++(0,-5.5);
    \draw[copies line] (A)--(X);
    \copiesAxis{H}
    \fill (X) circle[radius=1.08pt];
    \node[copies letter,above right=3.1pt] at (X) {$X$};
    \node[copies letter,above left=3.5pt] at (H) {$H$};
  \end{scope}
\begin{scope}[xshift=2*\copiesStep pt]
    \foreach \row/\first/\second/\third in {36/J/K/H,0/J/H/K,-36/H/J/K}{
      \coordinate (A) at (-\copiesRadius,\row);
      \coordinate (B) at ( \copiesRadius,\row);
      \coordinate (\first)  at (-27,\row);
      \coordinate (\second) at (-2,\row);
      \coordinate (\third)  at (\copiesFoot,\row);
      \copiesAxis{H}
      \foreach \markname in {J,K}{
        \draw[copies line] (\markname)++(0,-3.2)--++(0,6.4);
        \node[copies letter,below=6.2pt] at (\markname) {$\markname$};
      }
      \node[copies letter,above=4.7pt] at (H) {$H$};
    }
  \end{scope}
\end{tikzpicture}
\end{adjustbox}
\caption{Two diameters through \(O\), a section through the cap at \(A\),
and the three possible places of \(H\) among two marks \(J,K\) named in
order from \(A\). Only in the top row do both marks fall in \(AH\).}
\label{fig:copies}
\end{figure}

\Needspace{6\baselineskip}
\leannote{route}{\leandecl{surface_map_yes}, \leandecl{surface_cap_height}. Sections of a cone give the cap area.}
\begin{proposition}[The shadow of a uniform sphere]\label{st:14}
Let \(H\) be the foot of \(X\) on the diameter \(AB\). The plane through
\(H\) at right angles to \(AB\) cuts off on the side of \(A\) a fraction
\(AH/AB\) of the sphere's surface, equal to the chance of yes at \(B\).
Thus a point chosen uniformly by area on the sphere projects to a point
uniform by length on the diameter.
\end{proposition}
\begin{proof}
Join \(AX\) as in the middle of Figure~\ref{fig:copies}. Whether the cap
at \(A\) is smaller or larger than a hemisphere, Archimedes
gives its curved surface the area of a disc of radius \(AX\). The whole
surface has the area of four discs bounded by great circles,
hence of one disc of radius \(AB\), since the areas of discs are as the
squares of their diameters by Euclid.\cite{Archimedes}

By the same comparison the cap has fraction \(AX^2/AB^2\) of the whole,
which is \(AH/AB\) by Proposition~\ref{st:2}. At the centre both fractions are
half by symmetry, and at the two ends they are zero and one.
The cap consists of those points whose feet lie in \(AH\), so the
chance that the foot falls in any initial segment equals the fraction
of the diameter that the segment occupies.
\end{proof}

\Needspace{6\baselineskip}
\leannote{route}{\leandecl{area_repeat}. Integrate the power of the reading over the diameter.}
\begin{corollary}[One mark against \(k\) others]\label{st:15}
Draw one point uniformly by area on the sphere and aim all \(k\) tests at \(B\).
The chance that all \(k\) answer yes is one in \(k+1\). With a fresh independent
draw for each test, the chance that every answer is yes would halve at each step.
\end{corollary}
\begin{proof}
The foot \(H\) now takes its place among the \(k\) marks of Construction~\ref{st:7},
as it does among \(J,K\) in Figure~\ref{fig:copies}. For every answer to
be yes, all the marks must fall between \(A\) and \(H\), so \(H\) must
stand nearest \(B\). Before the marks are put in order, they and \(H\)
are independent and uniform on \(AB\), by Proposition~\ref{st:14} and Postulate~\ref{st:12}.
Each of the \(k+1\) points has the same chance of standing nearest \(B\),
and ties have probability zero.
With a fresh draw for each test the foot changes along with the mark,
giving \(k\) independent comparisons with even chances.
\end{proof}

With two tests at \(B\), the chance that both answer yes is \(1/2\) for the poles, \(1/4\) for the equator and \(1/3\) for the uniform sphere. Every point on the equator gives the same chances as \(C\) and \(D\) in Example~\ref{st:13}. If both tests answer yes, all three sources remain possible, while a yes followed by a no rules out the poles.

\Needspace{21\baselineskip}
\begin{definition}[Two counts]\label{st:16}
Let a finite source \(V\) choose among \(N\) distinct known points
with specified positive weights. Compare it with a source \(U\) uniform
by area on the sphere or by arc length on a great circle containing \(V\).
Write \(V\) also for the set of points. A record is possible if its probability is positive and impossible if it is zero. The \emph{first change}
\(d(V,U)\) is the least number of separate tests, one per copy, for
which some choice of directions and answers gives different probabilities.
\emph{Exclusion} means that some record is possible under \(U\) and impossible under \(V\).
Write \(e(V,U)\) for the fewest tests needed for exclusion.
\end{definition}
\begin{modern}
For a measurement record with answers \(\varepsilon_j=\pm1\) at \(B_j\), take the projectors \(P_B^{(+)}=P_B\) for yes and \(P_B^{(-)}=\Id-P_B\) for no. The separate tests are nonadaptive single-copy measurements, so the product effect \(M\) (a positive operator at most the identity) and the probability of the record are
\[
 M=\bigotimes_{j=1}^k P_{B_j}^{(\varepsilon_j)},\qquad
 \Pr\nolimits_S(M)=\Tr\bigl(\rho_k(S)M\bigr)
   =\E_{X\sim S}\prod_{j=1}^k\Tr\bigl(P_XP_{B_j}^{(\varepsilon_j)}\bigr).
\]
By spectral decomposition, ray projectors span the Hermitian matrices on one copy. Their tensor products span those on \(k\) copies and, as the directions vary, occur as effects of records with all answers yes. Thus the record probabilities determine \(\rho_k(S)\), which gives the probabilities for joint measurements too.
\par\smallskip
For the sphere write \(U=U_2\), the Haar distribution of pure qubits, invariant under every unitary change of basis. With either choice of \(U\), let \(M\) range over these product effects. For~\(k\ge1\),
\[
 \begin{aligned}
 d(V,U)&=\min\{k\mid \rho_k(V)\ne\rho_k(U)\},\\
 e(V,U)&=\min\{k\mid \exists M,\ \Tr(\rho_k(V)M)=0<\Tr(\rho_k(U)M)\}.
 \end{aligned}
\]
Exclusion here asks for one-sided unambiguous discrimination of the two average states by separate tests. One record must identify \(U\) without error, as in the criterion of Chefles.\cite{CheflesLocal} It must be impossible at every point of \(V\), while all other records may be inconclusive. Bandyopadhyay, Jain, Oppenheim, and Perry allow such an inconclusive outcome in \emph{unambiguous exclusion}. In \emph{conclusive exclusion} every possible outcome must rule out a candidate.\cite{Bandy}
\end{modern}

\Needspace{6\baselineskip}
\leannote{stronger}{\leandecl{one_per_point}, \leandecl{all_no_weighted}, \leandecl{area_positive}, \leandecl{arc_prob_pos}. Any great circle suffices.}
\begin{proposition}[One answer rules out one point]\label{st:17}
It takes one test for each of the \(N\) points to rule out \(V\).
Aim one test at each point and take the record in which all \(N\) answer no.
No finite record can rule out \(U\).
\end{proposition}
\begin{proof}
For a test at \(B\), a yes rules out \(A\) alone and a no rules out
\(B\) alone, for only at those points does one of the chords in Theorem~\ref{st:6}
shrink to a point. At any point that none of the answers rules out,
each answer has positive chance and so, by independence given that
point, does the whole record.

Thus fewer than \(N\) answers leave at least one point of \(V\), whose
weight is positive, while a no at each of the \(N\) points rules them
all out. The points ruled out by a finite record have neither area nor
arc length, so the chance of the record is positive almost everywhere
under \(U\) and hence positive on average. Thus \(e(V,U)=N\).
\end{proof}

\begin{modern}
Even joint measurements on qubits need \(N\) copies to rule out the finite source, by Chefles' independence criterion and the support condition of Rudolph, Spekkens, and Turner.\cite{CheflesCopies} For \(k<N\), the \(k\)th tensor powers of any \(k+1\) distinct rays of \(V\) span the symmetric subspace fixed by permutations of the copies. A symmetric vector orthogonal to them gives a homogeneous polynomial of degree \(k\) in two variables vanishing on \(k+1\) lines, hence the zero polynomial and the zero vector. A positive effect with zero expectation on those powers annihilates them, hence the whole subspace, including every tensor power from \(U\).
\end{modern}
 \Needspace{14\baselineskip}
\section{Four points on a circle and four on a sphere}\label{sec:four-points}
If all \(N\) tests answer no, the record can rule out \(N\) points wherever they lie. To see whether fewer tests can change a probability, score yes as \(+1\) and no as \(-1\). For a fixed point the mean score is then the signed height \(h_B(X)\) of \(X\) towards the test pole \(B\), which is twice the chance of yes less one.

\Needspace{13\baselineskip}
\leannote{stronger}{\leandecl{agree_iff_heights}. The means can be arbitrary linear functionals on functions of \(X\). Include the empty product \(1\).}
\begin{proposition}[Heights and records]\label{st:18}
Two sources agree on every record of length \(k\), however the tests are aimed, if and only if they give the same mean to every product of at most \(k\) signed heights, with repetitions allowed.
\end{proposition}
\begin{modern}
The mean product of the scores is a spin correlation. With \(h_B(X)=x\cdot b=2p(X,B)-1\), the probability of a specified record at \(X\) is
\[
 \Tr(P_X^{\otimes k}M)=2^{-k}\prod_{j=1}^k\bigl(1+\varepsilon_j h_{B_j}(X)\bigr).
\]
The equality \(\rho_k(S)=\rho_k(T)\) is equivalent to
\[
 \E_{X\sim S}\prod_{j=1}^m h_{B_j}(X)
 =\E_{X\sim T}\prod_{j=1}^m h_{B_j}(X)
 \qquad(1\leq m\leq k,\ B_1,\ldots,B_m\text{ arbitrary}).
\]
\end{modern}
\begin{proof}
The foot of \(X\) divides the diameter into the two lengths of Theorem~\ref{st:6}. Their difference, taken in units of the diameter, is the signed distance of the foot from the centre in units of the radius. Thus the mean score at \(X\) is its height.

Keep \(X\) fixed while multiplying the scores of any chosen tests. Their independence makes the mean of the product the product of the heights. If the records agree in probability, they give the same mean for this product, even when some answers are ignored. Conversely, the chance of a prescribed answer at \(X\) is one half of the sum or difference of one and the corresponding height. Multiplying these chances and opening the brackets uses only products of at most \(k\) heights, so their means determine the chance of the whole record.
\end{proof}

Heights along three perpendicular axes are coordinates. Their products, such as \(x^2y\), are the monomials that make up polynomials. This gives the test for agreement in the theory of \emph{spherical designs}. A set of equally weighted points is a design of strength at least \(k\) if it gives the same mean as the sphere to every polynomial of degree at most \(k\). Delsarte, Goethals, and Seidel give as examples the regular polygons on their circles and the five solids on their spheres.\cite{DGS} The exact strength is the last degree through which the means agree, one less than the number of tests at the first change. In Euclid's order the strengths are \(2,3,3,5,5\). The same five sets of vertices occur in McLaren's rules for integration on the sphere.\cite{McLaren}

For points on a great circle, project the unit test direction into the plane of the circle. A test perpendicular to the plane gives height zero throughout. Otherwise the height is the length of the projection times the cosine of its angle with the moving unit radius.

\Needspace{10\baselineskip}
\leannote{route}{\leandecl{multiplied_sum}, \leandecl{polygon_heights}. A sum of sine differences cancels in pairs.}
\begin{lemma}[Equal steps round a circle]\label{st:19}
Take \(n\geq3\) equally spaced points of a great circle, with equal weights. Multiply their directed angles from a fixed radius by any positive integer less than \(n\). The centre of gravity of the resulting points, counting repetitions, lies at the centre of the circle. The original points give the same mean as the whole circle to every product of fewer than \(n\) heights.
\end{lemma}
\begin{proof}
Multiplying the angles by \(m\) changes each step round the polygon to a turn of \(m\) sides. This turn permutes the resulting points, even when the path traces a smaller polygon several times. It therefore fixes their centre of gravity. Since it is more than zero and less than a full turn, it fixes only the centre of the circle in its plane.

To see what a product of heights does to the turn, take two radii making equal angles on opposite sides of a third, as in Figure~\ref{fig:turns}. The midpoint of their chord lies on the line of the third radius. Its projection on a fixed diameter is the mean of the two projections, so that, for directed angles \(\alpha,\beta\),
\[
 \cos\alpha\,\cos\beta
   =\tfrac12\bigl(\cos(\alpha+\beta)+\cos(\alpha-\beta)\bigr).
\]
The distance to the midpoint is signed along the middle radius, which allows the chord to pass to the other side of the centre.

Let \(\theta\) be the angle of the moving radius. Multiplying \(\cos(m\theta+\gamma)\) by \(\cos(\theta+\beta)\) replaces \(m\) by \(m+1\) and \(m-1\). After \(k\) factors the product is a sum of constant multiples of projections at angles \(m\theta+\gamma\), with \(|m|\le k\) and \(\gamma\) fixed. For \(0<|m|<n\) each projection has mean zero on the vertices, which still balance after reflection or a fixed turn. Its mean on the circle is zero too, since a whole number of turns covers the circle uniformly. Terms with \(m=0\) are constant on both.\cite{Fourier}
\end{proof}

\begin{figure}[htbp]
\centering
\begin{adjustbox}{max width=\linewidth}
\begin{tikzpicture}[scale=1.67]
\foreach \offset/\pathlist in {0/{(A)--(B)--(C)--(D)--(E)--cycle},2.78/{(A)--(C)--(E)--(B)--(D)--cycle}}{
\begin{scope}[shift={(\offset,0)}]
 \coordinate(O) at (0,0);
 \draw[aux] (O) circle(1);
 \foreach \L/\a in {A/90,B/162,C/234,D/306,E/18}{
 \coordinate (\L) at (\a:1);
 \node[lab] at (\a:1.14) {$\L$};
 \fill (\L) circle(.7pt);}
 \draw[edge] \pathlist;
 \fill (O) circle(.68pt) node[lab,below] {$O$};
\end{scope}}
\begin{scope}[shift={(5.56,0)}]
\coordinate (O) at (0,0);
\coordinate (R) at (1,0);
\coordinate (U) at (32:1);
\coordinate (V) at (86:1);
\coordinate (W) at (-22:1);
\coordinate (H) at ($(V)!.5!(W)$);
\coordinate (K) at (H|-O);
\draw[aux] (O) circle(1);
\draw[edge] (-1,0)--(R) (V)--(O)--(W) (O)--(U);
\draw[focus] (V)--(W);
\draw[hidden] (H)--(K);
\draw[aux] (0:.35) arc (0:32:.35) (32:.235) arc(32:86:.235) (-22:.235) arc(-22:32:.235);
\mydot[below left]{O}{O}\mydot[right]{R}{R}
\mydot[above]{V}{V}\mydot[right]{U}{U}\mydot[below right]{W}{W}
\mydot[above left,xshift=-6.5pt,yshift=.45pt]{H}{H}\mydot[below right,xshift=-1pt]{K}{K}
\end{scope}
\end{tikzpicture}
\end{adjustbox}
\caption{Doubling the angles from \(OA\) visits the same five points in the order \(A,C,E,B,D\). On the right \(OU\) bisects the angle between \(OV\) and \(OW\). With \(\angle ROU=\alpha\) and \(\angle UOV=\beta\), the projection \(OK\) of the chord's midpoint \(H\) measures \(\cos\alpha\cos\beta\) in units of the radius.}
\label{fig:turns}
\end{figure}

The polygon agrees with its circle through all but the last of the \(n\) tests. On the sphere no choice of positive weights, equal or unequal, can postpone the first change so long.

\Needspace{6\baselineskip}
\leannote{formal}{\leandecl{greatest_weight_gain}.}
\begin{lemma}[A point of greatest weight]\label{st:20}
Among \(N\geq3\) distinct points of positive weight on the sphere, choose one of greatest weight and aim \(N-1\) tests at it. The chance that all answer yes is greater than for the uniform sphere.
\end{lemma}
\begin{proof}
Whenever the source chooses the point at which the tests are aimed, all answer yes. The chance of drawing it is at least one in \(N\), the probability of this record on the uniform sphere by Corollary~\ref{st:15}. Only the opposite pole makes yes impossible, so at least one other point contributes a positive probability.
\end{proof}

\Needspace{11\baselineskip}
\leannote{formal}{\leandecl{polygon_counts}, \leandecl{sphere_counts}.}
\begin{theorem}[A polygon and its circle, a finite set and its sphere]\label{st:21}
For a regular \(n\)-gon with equal weights on its vertices \(V_n\), the first change in probability comes when one record can rule out every vertex. For \(N\geq3\) distinct points of positive weight on the sphere, a probability changes sooner. With \(U\) uniform by arc length on the great circle in the first case and by area on the sphere in the second,
\[
 \begin{aligned}
 d(V_n,U)&=e(V_n,U)=n &&(n\ge3),\\
 d(V,U)&\le N-1<e(V,U)=N &&(N\ge3).
 \end{aligned}
\]
\end{theorem}
\begin{proof}
Exclusion takes one copy per point (Proposition~\ref{st:17}) and already gives a difference. On the circle Lemma~\ref{st:19} gives agreement on products of fewer than \(n\) heights, hence on all shorter records by Proposition~\ref{st:18}. On the sphere a point of greatest weight gives a difference at \(N-1\) copies by Lemma~\ref{st:20}.\cite{Cardinality}
\end{proof}

\Needspace{6\baselineskip}
\begin{example}[The square and the tetrahedron]\label{st:22}
Choose a vertex with equal chances in each figure. The square agrees with its circle through three tests, the tetrahedron with its sphere through two. With three tests at one tetrahedral vertex, the chance that all answer yes is \(5/18\) for the tetrahedron and \(1/4\) for the sphere. Now aim one test at each vertex of either figure. The record in which all four answer no is impossible for the vertices, yet has chance \(1/128\) on the circle and \(1/45\) on the sphere.
\end{example}
\begin{figure}[htbp]
\centering
\begin{adjustbox}{max width=\linewidth}
\begin{tikzpicture}
\begin{scope}[shift={(-4.9,0)}]
 \coordinate (O) at (0,0);
 \coordinate (E) at (1.62,0); \coordinate (F) at (0,1.62);
 \coordinate (G) at (-1.62,0); \coordinate (K) at (0,-1.62);
 \coordinate (X) at (32:1.62); \coordinate (H) at (X|-O);
 \draw[aux] (O) circle(1.62) (E)--(G) (F)--(K);
 \draw[edge] (E)--(F)--(G)--(K)--cycle;
 \draw[focus] (O)--(X);\draw[hidden] (X)--(H);
 \mydot[right]{E}{E}\mydot[above]{F}{F}\mydot[left]{G}{G}\mydot[below]{K}{K}
 \mydot[below left]{O}{O}\mydot[above right]{X}{X}\mydot[below left]{H}{H}
\end{scope}
\foreach \offset in {0,4.8}{
\begin{scope}[shift={(\offset,0)}]
 \coordinate(E) at (-1.83,-1.52); \coordinate(F) at (1.83,-.92);
 \coordinate(G) at (.61,.92); \coordinate(K) at (-.61,1.52);
 \coordinate(A) at (.61,-1.52); \coordinate(C) at (-1.83,.92);
 \coordinate(D) at (-.61,-.92); \coordinate(J) at (1.83,1.52);
 \ifdim\offset pt=0pt
   \draw[aux](E)--(A)--(G)--(C)--cycle (C)--(K)--(J)--(F)--(A) (G)--(J);
   \draw[hidden](E)--(D)--(K) (D)--(F);
   \draw[edge,dashed](E)--(F)--(K)--cycle;
 \else
   \draw[edge](K)--(E)--(F);
   \draw[edge,dash pattern=on 3pt off 3.32pt](F)--(K);
 \fi
 \draw[focus](E)--(G)--(K) (G)--(F);
 \mydot[below left]{E}{E}\mydot[right]{F}{F}\mydot[right,yshift=-1pt,xshift=1pt]{G}{G}\mydot[above]{K}{K}
\end{scope}}
\end{tikzpicture}
\end{adjustbox}
\caption{Two choices of four points. At the left \(OH\) is the projection of \(OX\) onto \(OE\). In the cube, alternate vertices give \(E,F,G,K\), each joined to the other three across square faces. The last drawing retains the six face diagonals.}
\label{fig:four}
\end{figure}

\begin{proof}
For the square, Theorem~\ref{st:21} gives agreement through three copies. Draw two perpendicular diameters as in Euclid.\cite{Square} If \(u,v\) are the projections of the unit radius \(OX\) towards \(E,F\) in Figure~\ref{fig:four}, the four heights are \(u,-u,v,-v\), so the chance that all four answer no is
\[
 \frac{(1-u^2)(1-v^2)}{16}=\frac{u^2v^2}{16}.
\]
Double the angle \(\theta\) from \(OE\) to \(OX\), measured towards \(F\). The new projection towards \(F\) is \(\sin 2\theta=2uv\). The radius still runs uniformly round the circle, so its squared projections have equal means and sum to one. The required mean is \(1/(4\cdot2\cdot16)=1/128\).

Take alternate vertices of an inscribed cube. They form a regular tetrahedron since all six edges are face diagonals.\cite{Cube} On the axes through opposite face centres, the three projections of a unit radius to a vertex have the same length \(1/\sqrt3\). In passing among the four selected vertices, each sign occurs twice on each axis, and on any two axes each of the four pairs of signs occurs once.

It follows that the mean of each projection is zero, the mean of its square is \(1/3\), and the mean product of two different projections is zero. The sphere has the same means by reflection and by the equality of the three axes. Since a height on any line is a sum of the three projections multiplied by fixed factors, Proposition~\ref{st:18} gives agreement through two copies. A test at one vertex answers yes with chance \(1/3\) for each of the other three, by Theorem~\ref{st:11}. With three tests at that vertex the chance that all answer yes is \((1+3/27)/4=5/18\), against \(1/4\) on the sphere.

For one test at each vertex, keep the point on the sphere fixed and take its four heights \(a,b,c,d\) towards the tetrahedral vertices. Exchanging point and vertex preserves the height, the cosine of the angle between their radii. Thus the four heights have mean zero and mean square \(1/3\), giving
\[
 a+b+c+d=0,\qquad a^2+b^2+c^2+d^2=4/3 .
\]
In the product \((1-a)(1-b)(1-c)(1-d)\) the odd terms cancel on averaging over opposite points, while the six pair products sum to \(-2/3\) by squaring the first equality. For the last term, \((a+b)^2=(c+d)^2\) gives \(2(ab-cd)=c^2+d^2-a^2-b^2\). Squaring and collecting terms gives
\[
 8abcd=(a^2+b^2+c^2+d^2)^2-2(a^4+b^4+c^4+d^4).
\]
Each absolute height is uniform from zero to one by Proposition~\ref{st:14}. Its fourth power has mean \(1/5\), since the absolute height has one chance in five of exceeding four independent uniform marks. Thus the mean of \(abcd\) is \(\bigl(16/9-8/5\bigr)/8=1/45\), and the chance that all four answer no is \((1-2/3+1/45)/16=1/45\).
\end{proof}
\begin{modern}
The four binary tests use four copies. The same tetrahedron gives a single measurement on one qubit. The four effects \(P_X/2\) sum to \(I\), and their probabilities determine the state. Rest the tetrahedron on any three vertices and the fourth stands above their centre. This shape suggests our name for a symmetric informationally complete measurement (SIC-POVM). We call it a \emph{quantum caltrop}, or \emph{caltrop} for short.\footnotemark\ In dimension \(s\) it has \(s^2\) effects \(P_X/s\), with transition probability \(1/(s+1)\) between distinct rays.\cite{Caltrop}
\end{modern}
\footnotetext{\emph{We dispense with SIC-POVM due to its overly cumbersome nature.}\label{fn:caltrop}}
 \Needspace{14\baselineskip}
\section{The shadow of a broken line}\label{sec:one-vertex}

\noindent\makebox[0pt][l]{\hspace{\dimexpr\linewidth+\marginparsep\relax}\raisebox{-27.57pt}[0pt][0pt]{\makebox[\marginparwidth][c]{\begin{tikzpicture}[EL,x=1pt,y=1pt,baseline=0pt,tag/.style={font=\fontsize{8.5}{9}\selectfont,inner sep=.5pt}]
\begin{scope}[yshift=51pt]
\draw[black!43,line width=.43pt] (0,0) circle[radius=39pt];
\draw[black!59,line width=.56pt] (-13.0000,6.3850)--(39.0000,0.0000)--(-13.0000,28.1671)--(-13.0000,-34.5521)--(39.0000,0.0000);
\draw[black!58,line width=.49pt,dash pattern=on 1.45pt off 1pt] (-13.0000,6.3850)--(-13.0000,-0.0000) (-13.0000,-34.5521)--(-13.0000,-0.0000) (-13.0000,28.1671)--(-13.0000,-0.0000);
\draw[ELcarbon,line width=.70pt] (-39.0000,-0.0000)--(39.0000,0.0000);
\node[tag] at (-45.5000,-0.0000) {$A$};
\node[tag] at (45.5000,0.0000) {$B$};
\fill[ELcarbon] (39.0000,0.0000) circle[radius=1.25pt] (-13.0000,6.3850) circle[radius=1.25pt] (-13.0000,-34.5521) circle[radius=1.25pt] (-13.0000,28.1671) circle[radius=1.25pt];
\filldraw[fill=white,draw=ELcarbon,line width=.55pt] (-13.0000,-0.0000) circle[radius=1.58pt];
\end{scope}
\begin{scope}[yshift=-51pt]
\draw[black!43,line width=.43pt] (0,0) circle[radius=39pt];
\draw[black!59,line width=.56pt] (-13.0000,6.3850)--(39.0000,0.0000)--(-13.0000,28.1671)--(-13.0000,-34.5521)--(39.0000,0.0000);
\draw[black!58,line width=.49pt,dash pattern=on 1.45pt off 1pt] (-13.0000,6.3850)--(-9.8821,-3.2109) (-13.0000,-34.5521)--(-21.9132,-7.1200) (-13.0000,28.1671)--(-3.4805,-1.1309);
\draw[ELcarbon,line width=.70pt] (-37.0912,-12.0517)--(37.0912,12.0517);
\node[tag] at (-43.2731,-14.0603) {$A$};
\node[tag] at (43.2731,14.0603) {$B$};
\fill[ELcarbon] (39.0000,0.0000) circle[radius=1.25pt] (-13.0000,6.3850) circle[radius=1.25pt] (-13.0000,-34.5521) circle[radius=1.25pt] (-13.0000,28.1671) circle[radius=1.25pt];
\filldraw[fill=white,draw=ELcarbon,line width=.55pt] (-9.8821,-3.2109) circle[radius=1.58pt] (-21.9132,-7.1200) circle[radius=1.58pt] (-3.4805,-1.1309) circle[radius=1.58pt];
\end{scope}
\end{tikzpicture}
 \unskip}}}\ignorespaces
A slight turn of the diameter in Example~\ref{st:22} can separate the feet of the three vertices behind the centre. The open circles in the margin mark their feet. To see whether a turn could reveal a difference sooner, compare two points of the sphere by using each in turn as the pole of the test. If rotations of the figure carry any of its equally likely vertices to any other, no turn reveals a difference sooner (Theorem~\ref{st:26}).

\Needspace{6\baselineskip}
\begin{definition}[Equal roles for the vertices]\label{st:23}
Give the vertices of \(V\) equal weights and suppose that for any two
vertices some rotation about the centre \(O\) takes the first to the
second and carries \(V\) onto itself. The rotations preserving \(V\) then act transitively on it. Fix a vertex \(B\). For \(V\)
and the uniform sphere \(U\) the difference of means is
\[
   \Delta(g)=\E_{X\sim V}g(X)-\E_{X\sim U}g(X).
\]
\end{definition}
\Needspace{18\baselineskip}
Given \(X\), all \(k\) tests at a vertex \(B\) answer yes with chance \(p(X,B)^k\).

\leannote{stronger}{\leandecl{mean_score}. The poles need not be perpendicular.}
\begin{construction}[The sign of the score]\label{st:24}
Draw three mutually perpendicular radii to poles numbered
\(1,2,3\) and measure the signed heights \(x_1,x_2,x_3\) of \(X\)
towards those poles in units of the radius. For each of the \(k\) copies
write down the number of the pole to face, or \(0\) to leave that copy
unused. Make the tests in the order of the list \(I=(i_1,\ldots,i_k)\)
and count how often the answer is no. Give the list a score of \(+1\)
if the count is even and \(-1\) if it is odd. With \(x_0=1\), the
mean score for a given \(X\) is
\[
                 g_I(X)=x_{i_1}\cdots x_{i_k}.
\]
Thus \((1,0,1)\) scores \(+1\) when the two answers agree and \(-1\)
when they differ, giving a mean of \(x_1^2\).
\end{construction}
\begin{modern}
Write \(D_k=\rho_k(V)-\rho_k(U)\) for the difference of the two average states. For the three chosen poles \(E_j\) take the Pauli observables \(\sigma_j=2P_{E_j}-\Id\) with outcomes \(\pm1\). With \(\sigma_0=\Id\) for an unused copy, the product
\(\Sigma_I=\sigma_{i_1}\otimes\cdots\otimes\sigma_{i_k}\) satisfies
\[
   g_I(X)=\Tr(P_X^{\otimes k}\Sigma_I),\qquad
   \Delta(g_I)=\Tr(D_k\Sigma_I).
\]
\end{modern}

\begin{proof}
Each no reverses the sign, so the score is the product of the individual
signs, with \(+1\) for a copy left unused. By the proof of Proposition~\ref{st:18} each sign
has mean \(x_{i_j}\) for the given point, and by Postulate~\ref{st:12} the
answers are then independent.
\end{proof}

\Needspace{20\baselineskip}
\leannote{stronger}{\leandecl{score_kernel}, \leandecl{area_squares}. Symmetries need only preserve scalar products.}
\begin{lemma}[A sum of squares]\label{st:25}
For two points \(X,Y\) of the sphere, multiply their mean scores for
the same list and add over all ordered lists of length \(k\). The sum is
\[
       \sum_I g_I(X)g_I(Y)=\bigl(1+h_Y(X)\bigr)^k=2^k p(X,Y)^k .
\]
Under the assumptions of Definition~\ref{st:23}, aim all \(k\) tests at
\(B\). For the record in which all answer yes, the excess of the
probability for the vertices over that for the sphere is a sum of squares,
\[
       q_k(V,B)-\frac{1}{k+1}
         =\frac{1}{2^k}\sum_{I\in\{0,1,2,3\}^k}\Delta(g_I)^2 .
\]
\end{lemma}
\begin{modern}
At a vertex this excess is the squared Hilbert--Schmidt distance between the two average states, the sum of the squared moduli of their entrywise differences. The first sum is \(2^k|\braket{Y}{X}|^{2k}\), and
\[
   \Tr(D_k P_B^{\otimes k})=\Tr(D_k^2)
      =2^{-k}\sum_I\bigl(\Tr(D_k\Sigma_I)\bigr)^2 .
\]
In Roy and Scott's form of the Welch bound,
\(\Tr(D_k^2)\) is the mean of
\(|\braket{Y}{X}|^{2k}\) over two independent vertices minus \(1/(k+1)\).\cite{Welch}
Womersley gives the same excess as a sum of squares of the means of spherical harmonics over the points. It also enters the error formula of Castellano et~al.\cite{Womersley}.
\end{modern}

\begin{proof}
The height of \(X\) towards \(Y\) can be measured by going from \(O\)
to \(X\) in three steps and projecting each step on the line \(OY\).
Each projection gives a product of two heights, one belonging to each
point. The three products add up to \(h_Y(X)\).

Drop \(XL\) perpendicular to the plane of the first two axes, and from
\(L\) drop \(LK\) perpendicular to the first axis
(Figure~\ref{fig:vertex-projection}). The third axis and \(LX\) are
both perpendicular to the plane, hence parallel by
Euclid.\cite{ThreeAxes} Thus \(OK,KL,LX\) run along the
three chosen directions, with signed lengths \(x_1,x_2,x_3\). Together they form a broken line from \(O\) to \(X\).

\begin{figure}[htbp]\centering
\begin{adjustbox}{max width=\linewidth}
\begin{tikzpicture}[x=1pt,y=1pt,font=\small,
    lab/.append style={inner sep=3pt},
    square/.style={draw=secondary,line width=.5pt}]
\def\vradius{186}
  \pgfmathsetmacro{\vbase}{\vradius/sqrt(60)}
  \pgfmathsetmacro{\vrise}{\vradius/sqrt(8)}
  \begin{scope}
\coordinate (O) at (0,0);
    \coordinate (K) at (6*\vbase,-\vbase);
    \coordinate (L) at (7*\vbase,.5*\vbase);
    \coordinate (X) at (7*\vbase,.5*\vbase+\vrise);
    \coordinate (R) at (\vbase,1.5*\vbase);
    \coordinate (S) at (0,\vrise);
    \draw[hidden,shorten >=11pt] (O)--(R)--(L);
    \draw[aux] (O)--(S)--(X);
    \draw[edge,preaction={draw=white,line width=3pt,
          shorten >=16pt,shorten <=16pt}] (O)--(X);
\draw[square] ($(K)!.05!(O)$)--++(\vbase/10,.15*\vbase)--($(K)!.1!(L)$);
    \pgfmathsetmacro{\vcorner}{.1/sqrt(5)}
    \draw[square,fill=white] ($(L)!\vcorner!(O)$)--++(0,.1*\vrise)
      --($(L)!.1!(X)$)--(L)--cycle;
    \draw[edge] (O)--(L);
    \draw[focus] (O)--(K)--(L)--(X);
    \mydot[left]{O}{O}\mydot[below]{K}{K}
    \mydot[right]{L}{L}\mydot[above]{X}{X}
  \end{scope}
  \begin{scope}[shift={({7*\vbase+34},{-\vbase})}]
\pgfmathsetmacro{\vfoot}{\vradius/sqrt(228)}
    \pgfmathsetmacro{\vheight}{\vfoot/sqrt(13)}
    \coordinate (O) at (0,0);
    \coordinate (K) at (6*\vfoot,30*\vheight);
    \coordinate (L) at (11*\vfoot,17*\vheight);
    \coordinate (X) at (13*\vfoot,27*\vheight);
    \coordinate (Y) at (\vradius,0);
    \coordinate (D) at (K |- O);
    \coordinate (E) at (L |- O);
    \coordinate (H) at (X |- O);
    \coordinate (T) at (L |- K);
    \draw[aux] (K)--(D) (L)--(E) (X)--(H);
    \foreach \p in {D,E,H}
      \draw[square] (\p)++(-4.5,0)--++(0,4.5)--++(4.5,0);
    \draw[square] (T)++(-4.5,0)--++(0,-4.5)--++(4.5,0);
    \draw[edge] (K)--(T)--(L) (H)--(Y);
    \draw[focus] (O)--(K)--(L)--(X) (O)--(H);
    \draw[edge] ($(K)!.5!(T)$)++(-1,-3)--++(2,6)
                ($(D)!.5!(E)$)++(-1,-3)--++(2,6);
    \foreach \p in {O,D,E,H,Y}{\mydot[below]{\p}{\p}}
    \mydot[above]{K}{K}\mydot[above]{T}{T}
    \mydot[below right]{L}{L}\mydot[above]{X}{X}
  \end{scope}
\end{tikzpicture}
\end{adjustbox}
\caption{The broken line \(OKLX\) in two views. At right look squarely at the plane through \(KL\) parallel to \(OY\). The triangle \(KTL\) appears in its true shape and \(KT=DE\). Here \(E,L,T\) line up only in projection. The feet \(D,E,H\) on \(OY\) need not fall in the order shown.}
\label{fig:vertex-projection}
\end{figure}

\Needspace{6\baselineskip}
Let \(D,E,H\) be the feet of \(K,L,X\) on \(OY\), counting advances
in the direction from \(O\) to \(Y\) as positive. To measure the
advance in the middle step, draw through \(K\) a parallel to
\(OY\), meeting the plane through \(E\) perpendicular to \(OY\) at
\(T\). This plane contains \(L\), and \(KT\) is perpendicular to it
by Euclid. Thus \(KDET\) is a rectangle, so \(DE=KT\), the projection of \(KL\) on that parallel. If \(K\) lies on \(OY\), take \(T\) at \(E\), and the two segments coincide.

Of the three heights \(y_1,y_2,y_3\) of \(Y\), the second measures
the projection on \(OY\) of a unit step from \(O\) towards pole \(2\).
For by Construction~\ref{st:7} and the proof of Proposition~\ref{st:18}, either pole has the same
height towards the other. The right triangle on this unit step is similar to
\(KTL\), since the steps are parallel and so are the lines on which
they fall. By Euclid the projection scales with
the step, and reversing the step reverses the advance.\cite{Project} Hence
\(DE=x_2y_2\). A step of length zero, or one
parallel or perpendicular to \(OY\), gives the same rule directly.
Measuring the other two steps in the same way gives
\[
    h_Y(X)=OD+DE+EH=x_1y_1+x_2y_2+x_3y_3 .
\]
With \(x_0=y_0=1\), each factor of \((1+h_Y(X))^k\) now offers four
terms. Choosing one term from each in order gives a list \(I\)
and the product \(g_I(X)g_I(Y)\). Since \(1+h_Y(X)=2p(X,Y)\) by
the proof of Proposition~\ref{st:18}, this gives the first identity.

Draw \(X,Y\) independently. At fixed \(Y\) take the difference of means
in \(X\). By Corollary~\ref{st:15},
\(\sum_I\Delta(g_I)g_I(Y)=2^k(q_k(V,Y)-1/(k+1))\).
The difference in \(Y\) gives \(\Delta(g_I)^2\) on the left for each \(I\).
The excess on the right is the same at
every vertex as at \(B\), for a rotation taking \(Y\) to \(B\)
permutes the equally likely vertices and preserves all the heights
measured towards a pole that turns with them. To average \(q_k(V,Y)\) over the sphere, average
first over \(Y\) for each vertex \(X\). The spherical mean of
\(p(X,Y)^k=p(Y,X)^k\) is again \(1/(k+1)\), so the mean excess is zero. Taking the difference of means over the second point
and dividing by \(2^k\) gives the stated excess.
\end{proof}

For \(k=1\) in Lemma~\ref{st:25}, \(\Delta(1)=0\) and the other
three differences are the heights of the vertices' centre of gravity
\(G\), since opposite heights on the sphere cancel. With \(G\) in
place of \(X\) in Figure~\ref{fig:vertex-projection},
Euclid applied to \(OKL\) and \(OLG\) gives
\(OG^2\) for the sum of their squares, so \(q_1(V,B)=(1+OG^2)/2\)
in units of the radius.\cite{Pythagoras} Give equal weights to the vertices of a regular
polygon on a circle of latitude. Turns about the polar axis carry
any vertex to any other, yet \(G\), the centre of the circle, is
\(O\) only at the equator. At every other latitude \(q_1(V,B)>1/2\).
\Needspace{23\baselineskip}
\leannote{stronger}{\leandecl{vertex_criterion}. The excess is positive at every length at which agreement fails.}
\begin{theorem}[One vertex suffices]\label{st:26}
Under the assumptions of Definition~\ref{st:23}, the vertices and the sphere
agree on every record of length \(k\), in all test directions, if and
only if, with all \(k\) tests at \(B\), the chance that all answer yes
is \(1/(k+1)\) for the vertices. At the first change this record of
length \(k\) is strictly more probable for the vertices than for the sphere.
\end{theorem}
\begin{modern}
A complex projective \(k\)-design reproduces the average state of \(k\) copies of a Haar-random pure state. We also say that it has strength at least \(k\). Here the same test on every copy, aimed at one vertex, gives the design criterion
\[
   \rho_k(V)=\rho_k(U)
    \quad\Longleftrightarrow\quad
   \Tr\bigl(\rho_k(V)P_B^{\otimes k}\bigr)=\frac1{k+1},
\]
and at \(k=d(V,U)\) the trace is strictly greater than \(1/(k+1)\).
\par\smallskip
In dimension \(s=2,3\), let \(U_s\) be the uniform distribution on pure states. The symmetric subspace has projector \(\Pi_{\rm sym}\) and dimension \(m=\binom{s+k-1}{k}\). For a finite pure-state ensemble \(V\), Roy and Scott give
\[
 \rho_k(U_s)=\frac{\Pi_{\rm sym}}{m},\qquad
 \rho_k(V)=\rho_k(U_s)
 \quad\Longleftrightarrow\quad
 \E_{X,Y\sim V}|\braket YX|^{2k}=\frac1m .
\]
Here \(X,Y\) are independent.\cite{Projective} If the mean over \(X\) is independent of \(Y\) on \(V\), one \(Y\) suffices. Mohammadpour and Waldron give this reduction for a uniform orbit of a finite unitary group.\cite{Orbit}
\end{modern}

\begin{proof}
Agreement includes the record in which every test faces \(B\), the vertex fixed in Definition~\ref{st:23}, and answers yes.
Conversely, if the sources give this record the same probability,
every square in Lemma~\ref{st:25} vanishes.
Inserting zeros in a list then gives agreement on the mean of every
product of at most \(k\) heights along the three axes. Projecting the
broken line on any other diameter expresses a height along it as a
sum of constant multiples of those three heights. Multiplying out
gives agreement for arbitrary directions, hence for all records by
Proposition~\ref{st:18}. Whenever agreement fails, the sum of squares is
positive.
\end{proof}

\Needspace{6\baselineskip}
\leannote{route}{\leandecl{area_parity}. Remove one factor at a time from the product of chances.}
\begin{corollary}[Parity of the answers at the first change]\label{st:27}
Under the assumptions of Definition~\ref{st:23}, at \(k=d(V,U)\) let all tests face \(B\) and count how often the
answer is no in each record. On passing from the sphere to the vertices,
the probability increases by the same amount for every record with an
even count and decreases by that amount for every record with an odd
count. The common increase is
\[
      q_k(V,B)-\frac1{k+1}=2^{-k}\Delta(h_B^k).
\]
\end{corollary}
\begin{proof}
Reverse one answer and leave all the others fixed. The two records
together prescribe only \(k-1\) answers, on which the sources agree,
so their probabilities change by equal amounts in opposite directions.
This is the alternating pattern that O'Shea describes for tables with fixed marginals.\cite{Parity}
By Theorem~\ref{st:26} the probability increases for the record in
which every answer is yes, and each reversal changes only the sign
of this difference.

Score the records as in Construction~\ref{st:24}, taking \(B\) for the first
pole. Each reversal changes the sign of the score as well, so each
of the \(2^k\) records contributes the same positive amount to the
increase in mean score. That increase is \(\Delta(h_B^k)\).
\end{proof}

Every lower power of the height towards \(B\) has the same mean for
both sources by Proposition~\ref{st:18}. To find, for a solid,
the first power whose mean differs, it remains to note the heights beneath one vertex and count
how many vertices lie at each.
 \Needspace{14\baselineskip}
\section{The five solids compared again}\label{sec:five-solids}

On each solid let the source choose a vertex uniformly. The margin shows the five solids to one scale, each with a vertex $B$ uppermost. Theorem~\ref{st:11} gives the feet of its neighbours on $AB$. On four solids every vertex has an opposite. On the dodecahedron the two poles and their neighbours leave twelve vertices to account for.

\Needspace{17\baselineskip}
\leannote{route}{\leandecl{transitive}, \leandecl{edge_reading}, \leandecl{height_sum}, \leandecl{diagonals}, \leandecl{diagonal_length}. Rotation matrices and coordinates give the levels.\FiveViews}
\begin{proposition}[Levels below a vertex]\label{st:28}
On each of the five solids any vertex can be carried to any other
by a rotation preserving the solid. With $B$ uppermost, a neighbour
has height $1-2r$ if a test at $B$ gives no there with chance $r$. On the
dodecahedron the six diagonals drawn from $B$ across its three faces
have the length of a cube edge in the same sphere, so all six end at
height $1/3$.

\displaylead The entries count the vertices \(X\) at each height \(h_B(X)\). A dash marks an empty level.
\[
\newcommand{\novtx}{\textnormal{\textcolor{black!35}{--}}}
\setlength{\arraycolsep}{6pt}
\begin{array}{@{}l*{9}{wc{2em}}@{}}
 \toprule
 \textnormal{Solid}
 &-1&-\dfrac{\sqrt5}{3}&-\dfrac{1}{\sqrt5}&-\dfrac13&0
 &\dfrac13&\dfrac{1}{\sqrt5}&\dfrac{\sqrt5}{3}&1\\
 \midrule
 \textnormal{Tetrahedron}  &\novtx&\novtx&\novtx&3&\novtx&\novtx&\novtx&\novtx&1\\
 \textnormal{Octahedron}   &1&\novtx&\novtx&\novtx&4&\novtx&\novtx&\novtx&1\\
 \textnormal{Cube}         &1&\novtx&\novtx&3&\novtx&3&\novtx&\novtx&1\\
 \textnormal{Icosahedron}  &1&\novtx&5&\novtx&\novtx&\novtx&5&\novtx&1\\
 \textnormal{Dodecahedron} &1&3&\novtx&6&\novtx&6&\novtx&3&1\\
 \bottomrule
\end{array}
\]
\end{proposition}
\begin{proof}
Turn the solid about the line through the centres of the sphere and
one face until each vertex of that face reaches the next. To see why
the other faces also fall into place, cut the sphere by the plane
bisecting an edge of the chosen face at right angles. The centres of
the two faces on that edge lie in the cutting plane. They are equally
distant from the midpoint of the edge because the faces are congruent
regular polygons, and equally distant from the centre of the sphere
by Pythagoras applied to the radii of the face circle and the sphere. Since the edge is
shorter than a diameter, the two circles about its midpoint and the
centre of the sphere have distinct centres and can meet in at most
two points.

Once the chosen face is in place, its centre occupies one intersection,
leaving the other for the centre of its neighbour. That centre and
the common edge fix the neighbouring face. Continuing across edges
accounts for the whole surface, and successive turns carry a vertex
along any path of edges.

In the octahedron and icosahedron Euclid puts a vertex at each end of
the axis of his construction, while in the cube a diagonal through its
centre is a diameter. Both ends of that diagonal remain vertices when
he builds the dodecahedron on the cube. Thus each of these four solids has at least
one pair of opposite vertices, and a turn carrying one of them to $B$
brings the other to $A$.\cite{Opposite}

In the order of Euclid's constructions,
$3,4,3,5,3$ edges meet at a vertex, with as many faces between them.
Counting the vertices face by face and dividing by these numbers
gives $4,6,8,12,20$. By the proof of Proposition~\ref{st:18}
a neighbour's height is twice its chance of yes less one, so
Theorem~\ref{st:11} gives $-1/3,0,1/3,1/\sqrt5,\sqrt5/3$, respectively.\cite{Heights}
The tetrahedron has only its three neighbours besides $B$. On the
octahedron the four neighbours fill the square between the poles,
while on the cube and icosahedron the neighbours and their opposites
fill two levels between the poles.

\begin{figure}[htbp]
\centering
\begin{minipage}[b]{\linewidth}\centering
\begin{adjustbox}{max width=\linewidth}
\begin{tikzpicture}[line join=round,line cap=round]
 \begin{scope}[x=1.87cm,y=1.87cm,yshift=1.5mm]
  \coordinate (B) at (270:1);
  \coordinate (R) at (198:1);
  \coordinate (T) at (126:1);
  \coordinate (U) at (54:1);
  \coordinate (S) at (-18:1);
  \coordinate (J) at ($(B)!{(3-sqrt(5))/2}!(T)$);
  \draw[aux] (0,0) circle[radius=1];
  \draw[edge] (B)--(R)--(T)--(U)--(S)--cycle;
  \draw[edge] (R)--(S);
  \draw[focus] (T)--(B)--(U);
  \mydot[below]{B}{B}\mydot[left]{R}{R}\mydot[right]{S}{S}
  \mydot[above left]{T}{T}\mydot[above right]{U}{U}
  \mydot[above left,xshift=-5pt]{J}{J}
 \end{scope}
 \begin{scope}[shift={(5.05cm,0cm)},x=2.17cm,y=2.17cm]
  \pgfmathsetmacro{\halfspan}{asin(sqrt(3*(3-sqrt(5)))/4)}
  \coordinate (O) at (0,0);
  \foreach \a/\n in {150/Rr,30/Ss,270/Ww}{
   \coordinate (\n) at (\a:{1/sqrt(2)});
   \draw[edge] (O)--(\n);
  }
  \foreach \a/\l/\r/\t/\u in {90/Rr/Ss/Tt/Uu,210/Ww/Rr/Vv/Xx,330/Ss/Ww/Yy/Zz}{
   \coordinate (\t) at ({\a+\halfspan}:1);
   \coordinate (\u) at ({\a-\halfspan}:1);
   \draw[edge] (\l)--(\t)--(\u)--(\r);
   \draw[focus] (\t)--(O)--(\u);
   \fill (\t) circle[radius=1.2pt] (\u) circle[radius=1.2pt];
  }
  \node[lab,fill=white,inner sep=1.3pt] at (O) {$B$};
  \mydot[left,xshift=-2.4pt,yshift=2.35pt]{Rr}{R}\mydot[right,xshift=2.4pt,yshift=2.35pt]{Ss}{S}\mydot[below]{Ww}{W}
  \node[lab,above] at (Tt) {$T$};
  \node[lab,above] at (Uu) {$U$};
 \end{scope}
 \begin{scope}[shift={(9.05cm,0cm)},x=2.27cm,y=2.27cm]
  \coordinate (aa) at (0,-1);
  \coordinate (bb) at (0,1);
  \coordinate (cc) at (0,0);
  \coordinate (ff) at ({sqrt(8)/3},{1/3});
  \coordinate (xx) at ({2/3},{sqrt(5)/3});
  \coordinate (nn) at ($(bb)!{(sqrt(5)-1)/2}!(ff)$);
  \coordinate (pp) at (nn-|bb);
  \coordinate (qq) at (xx-|bb);
  \coordinate (dd) at (ff-|bb);
  \draw[edge] (bb) arc[start angle=90,end angle=-90,radius=1]--cycle;
  \draw[aux] (xx)--(qq) (dd)--(ff);
  \draw[hidden] (nn)--(pp);
  \draw[edge] (bb)--(xx);
  \draw[focus] (bb)--(ff);
  \mydot[left]{aa}{A}\mydot[left]{bb}{B}\mydot[left]{cc}{C}
  \mydot[left]{dd}{D}\mydot[left]{pp}{P}\mydot[left]{qq}{Q}
  \mydot[right]{ff}{F}\mydot[above right]{xx}{X}
  \filldraw[fill=white,draw=black,line width=.6pt] (nn) circle[radius=1.55pt];
  \node[lab,below left,inner sep=1.6pt] at (nn) {$N$};
 \end{scope}
\end{tikzpicture}
\end{adjustbox}
\caption{One face of the dodecahedron, the three faces seen along $BA$,
and a semicircle on $AB$. The diagonals from $B$ have length $BF$,
the edges length $BX=BN$.}
\label{fig:solid-diagonals}
\end{minipage}\SolidAtCaption{\begin{minipage}[b]{\marginparwidth}\centering
  \begin{tikzpicture}[EL,x=1pt,y=1pt,tag/.style={font=\fontsize{8.5}{9}\selectfont,inner sep=.5pt,outer sep=0pt}]
\coordinate (p0) at (-0.0000,-21.5000);
\coordinate (p1) at (40.1694,-11.9080);
\coordinate (p2) at (-15.3433,25.3311);
\coordinate (p3) at (24.8261,34.9230);
\coordinate (p4) at (-24.8261,-34.9230);
\coordinate (p6) at (-40.1694,11.9080);
\coordinate (p8) at (-0.0000,-40.8512);
\coordinate (p9) at (24.8261,-34.9230);
\coordinate (p10) at (-24.8261,34.9230);
\coordinate (p11) at (0.0000,40.8512);
\coordinate (p12) at (-24.8261,-3.6121);
\coordinate (p13) at (-40.1694,-11.9080);
\coordinate (p14) at (40.1694,11.9080);
\coordinate (p16) at (24.8261,-3.6121);
\coordinate (p17) at (15.3433,25.3311);
\fill[black!5] (p16)--(p17)--(p2)--(p12)--(p13)--(p4)--(p8)--(p9)--(p1)--cycle;
\draw[black!53,line width=.53pt] (p1)--(p14) (p2)--(p10) (p3)--(p11) (p3)--(p14) (p3)--(p17) (p6)--(p10) (p6)--(p13) (p10)--(p11);
\draw[ELcarbon,line width=.74pt] (p0)--(p8) (p0)--(p12) (p0)--(p16) (p1)--(p9) (p1)--(p16) (p2)--(p12) (p2)--(p17) (p4)--(p8) (p4)--(p13) (p8)--(p9) (p12)--(p13) (p16)--(p17);
\filldraw[fill=ELcarbon,draw=white,line width=.35pt] (p17) circle[radius=1.72pt] (p2) circle[radius=1.72pt] (p13) circle[radius=1.72pt] (p4) circle[radius=1.72pt] (p9) circle[radius=1.72pt] (p1) circle[radius=1.72pt];
\fill[ELcarbon] (p0) circle[radius=1.18pt];
\node[tag] at ($(p0)+(0.000,7.000)$) {$B$};
\node[tag] at ($(p2)+(2.600,-6.300)$) {$T$};
\node[tag] at ($(p17)+(-2.600,-6.300)$) {$U$};
\end{tikzpicture}
 \par\vspace{.6pt}
  {\footnotesize Dodecahedron\par}
  \end{minipage}}
\end{figure}

\Needspace{5\baselineskip}
On the dodecahedron let $BRTUS$ be one of the three pentagons meeting
at $B$ (Figure~\ref{fig:solid-diagonals}). Where $RS$ cuts $BT$ at $J$,
the greater part $JT$ equals the side of the pentagon, and the whole
is to the greater part as the greater is to the less
by Euclid.\cite{Diagonal} Construction~\ref{st:9} cuts the cube edge $BF$ at $N$ in the same ratio, $BF/BN=BN/NF$. Its greater part $BN$ is also a pentagon side. Thus $JT=BN$, so $BT=BF$ and likewise $BU=BF$.

Swing each diagonal about $AB$ into the semicircle. Its far end falls at $F$, with foot $D$. For an edge, set the compass at $B$ and carry $BN$ to $X$ on the arc. The feet of $N$ and $X$ are $P$ and $Q$. Since $BX=BN$, the same square gives both $DP=BN^2/AB$ and $BQ=BX^2/AB$ (Construction~\ref{st:10} and Theorem~\ref{st:6}). Any two
of the faces meet only along an edge from $B$, so the six ends of
the diagonals are distinct. Together
with $B$ and its three neighbours they give ten vertices above the
centre, leaving just their ten opposites below it.
\end{proof}

\Needspace{16\baselineskip}
\leannote{route}{\leandecl{area_height_pow}, \leandecl{moments}. Integration replaces the comparison of independent marks.}
\begin{proposition}[The first power whose mean differs]\label{st:29}
All five solids agree with the sphere in the mean height and the mean
square. The mean cube first separates the tetrahedron from the sphere,
the fourth power separates the octahedron and cube, and the sixth
separates the icosahedron and dodecahedron.

With $B$ a vertex, put $h=h_B(X)$. For integers $j>0$ the mean $\E_U h^j$ is zero
for odd $j$ and $1/(j+1)$ for even $j$. In the order of Proposition~\ref{st:28},
\[
\begin{aligned}
 \E_V h&=0,\qquad \E_V h^2=1/3 &&\text{on each solid},\\
 \E_V h^3&=2/9 &&\text{on the tetrahedron},\\
 \E_V h^4&=1/3,\ 7/27,\ 1/5,\ 1/5 &&\text{on the other four},\\
 \E_V h^6&=13/75,\ 37/243 &&\text{on the last two}.
\end{aligned}
\]
On the four solids with opposite vertices $\E_V h^j=0$ for every odd $j$.
\end{proposition}
\begin{proof}
On the sphere opposite points cancel in each odd power. For an even power $j$, the absolute height is uniform on $[0,1]$ by Proposition~\ref{st:14}, and has one chance in $j+1$ of exceeding $j$ independent uniform marks, as in Example~\ref{st:22}. On the tetrahedron the three heights $-1/3$ balance
the single height $1$, while squaring and cubing give
\[
 \frac{1+3/9}{4}=\frac13,\qquad
 \frac{1-3/27}{4}=\frac29 .
\]
On the other solids opposite vertices cancel in every odd power,
so for the even powers it suffices to take one vertex from each pair.
The octahedron then gives the three heights $1,0,0$, and the cube
gives $1$ once and $1/3$ three times. Thus both give mean square $1/3$, and
their fourth powers give $1/3$ and $(1+3/81)/4=7/27$.

Measuring the squares in fifths for the icosahedron gives $5$ once
and $1$ five times. In ninths the dodecahedron gives $9$ once,
$5$ three times and $1$ six times. Taking the first three powers
of these squares gives the two rows of means
\[
\begin{array}{ccc}
 \dfrac{5+5}{6\cdot5}=\dfrac13 &
 \dfrac{5^2+5}{6\cdot5^2}=\dfrac15 &
 \dfrac{5^3+5}{6\cdot5^3}=\dfrac{13}{75},\\[9pt]
 \dfrac{9+3\cdot5+6}{10\cdot9}=\dfrac13 &
 \dfrac{9^2+3\cdot5^2+6}{10\cdot9^2}=\dfrac15 &
 \dfrac{9^3+3\cdot5^3+6}{10\cdot9^3}=\dfrac{37}{243}.
\end{array}
\]
Both sixth powers therefore have means greater than the sphere's $1/7$.
\end{proof}
\Needspace{23\baselineskip}
\leannote{stronger}{\leandecl{Solid.comparison}, \leandecl{comparison_placed}. The exact increase is given at every vertex.}
\begin{theorem}[The second comparison]\label{st:30}
On passing from the uniform source on the sphere to the vertices,
the first change in the probability of a record comes at three copies
for the tetrahedron, four for the octahedron and cube, and six for the
icosahedron and dodecahedron. With all the tests at any one vertex,
the probability that all answer yes is then greater for the solid.
To rule out every vertex of the solid by a single record takes as many copies as it
has vertices.
\end{theorem}
\begin{modern}
As complex projective designs, the five qubit ensembles have exact strengths \(2,3,3,5,5\), each one less than the least \(d\) for which the average states differ, \(\rho_d(V)\ne\rho_d(U)\). For tight designs, see Nasmith and H\"ohn.\cite{Tight}
\par\smallskip
Put a dodecahedral vertex at \(\ket0\), the \(+1\) eigenstate of Pauli \(Z\). Every joint measurement on five copies gives the same probabilities for the two sources. Measure \(Z\) on each of six copies, taking \(+1\) as yes. On replacing the Haar source by the dodecahedral vertices, the probability that all six answer yes increases by \(1/6804\), while the probability that the first five answer yes and the last answers no decreases by the same amount (Corollary~\ref{st:27}).
\end{modern}

\begin{proof}
For \(k\) tests at a vertex \(B\), the chance that all answer yes is
the mean of \(((1+h)/2)^k\). Below the first power whose mean differs
(Proposition~\ref{st:29}), every term in the expansion has the same mean
as on the sphere. Since rotations carry any vertex to any other
(Proposition~\ref{st:28}), this makes every squared difference of mean
scores in Lemma~\ref{st:25} vanish. Thus all records agree, however
the tests are aimed (Theorem~\ref{st:26}).

At that power \(d\) only the mean of \(h^d\) changes. Dividing this
difference by \(2^d\) gives the excess when all \(d\) tests at \(B\) answer yes. Exclusion takes one copy per vertex by Proposition~\ref{st:17}.
\[
\setlength{\arraycolsep}{8pt}
\renewcommand{\arraystretch}{1.25}
\begin{array}{@{}lccr@{\;=\;}l@{}}
 \toprule
 \text{Solid}&\text{First change }d&\text{Exclusion }e&
 \multicolumn{2}{c@{}}{\text{Excess }q_d(V,B)-1/(d+1)}\\
 \midrule
 \text{Tetrahedron} &3& 4&(2/9)/8&1/36\\
 \text{Octahedron}  &4& 6&(1/3-1/5)/16&1/120\\
 \text{Cube}        &4& 8&(7/27-1/5)/16&1/270\\
 \text{Icosahedron} &6&12&(13/75-1/7)/64&1/2100\\
 \text{Dodecahedron}&6&20&(37/243-1/7)/64&1/6804\\
 \bottomrule
\end{array}
\]
Each excess is positive, so this record detects the first change at \(d\) copies.
\end{proof}

\clearpage
\leannote{formal}{\leandecl{hexagon}, \leandecl{six_copies}.}
\begin{corollary}[Six copies]\label{st:31}
Compare the equally likely vertices of a regular hexagon with the
uniform source on its circle, and those of an icosahedron or a
dodecahedron with the uniform source on its sphere. In all three
cases the first change comes at six copies. To rule out the vertices
by a single record takes six, twelve and twenty copies, respectively.
\end{corollary}
\begin{proof}
Apply Theorem~\ref{st:21} to the hexagon and Theorem~\ref{st:30} to the two solids.
\end{proof}

In Euclid's comparison the cut at \(D\) gave two edges, \(AF\) and \(BF\). Return the five solids to that diameter (Figure~\ref{fig:all}). The three neighbours of \(B\) on the dodecahedron project to \(Q\), with \(BQ=DP\). The twenty vertices leave only six marks, \(B,Q,D\) and their reflections in \(C\). The six vertices with foot \(D\) give the same reading \(AD/AB=2/3\), the chance of yes at \(B\). Turn the test to face one of the six, and a no rules out that vertex alone.

\begin{figure}[!ht]
\centering
\begin{minipage}[b]{\linewidth}\centering
\begin{adjustbox}{max width=\linewidth}
\begin{tikzpicture}[x=4.41cm,y=4.41cm,line cap=round,line join=round]
  \coordinate (A) at (0,0); \coordinate (B) at (2,0);
  \coordinate (C) at (1,0); \coordinate (G) at (0,2);
  \coordinate (E) at (1,1); \coordinate (D) at ({4/3},0);
  \coordinate (F) at ({4/3},{sqrt(8)/3});
  \coordinate (H) at ({1-1/sqrt(5)},{2/sqrt(5)});
  \coordinate (K) at (H|-C);
  \coordinate (M) at ({1+1/sqrt(5)},{2/sqrt(5)});
  \coordinate (L) at (M|-C);
  \coordinate (N) at ($(B)!{(sqrt(5)-1)/2}!(F)$);
  \coordinate (P) at (N|-C);
  \coordinate (X) at ({1+sqrt(5)/3},{2/3});
  \coordinate (Q) at (X|-C);
  \coordinate (QQ) at ({1-sqrt(5)/3},0);
  \coordinate (DD) at ({2/3},0);
  \draw[aux] (A)--(G)--(C) (E)--(C) (H)--(K) (F)--(D) (M)--(L) (Q)--(X);
  \draw[edge] (A) arc[start angle=180,end angle=0,radius=1] (A)--(B);
  \draw[edge] (A)--(F)--(B)--(E) (B)--(M);
  \draw[hidden] (N)--(P);
  \draw[focus] (N)--(B)--(X) (D)--(P);
  \draw[aux] (A)++(0,.05)--++(.05,0)--++(0,-.05);
  \foreach \pt in {A,K,C,L,D,P,Q,B}{\mydot[below]{\pt}{\pt}}
  \mydot[below]{QQ}{Q'}\mydot[below]{DD}{D'}
  \mydot[above]{G}{G}\mydot[above]{E}{E}\mydot[above,xshift=-2pt]{F}{F}
  \mydot[above left,xshift=-3pt]{H}{H}\mydot[above right]{M}{M}
  \mydot[above right]{X}{X}
  \node[lab] at ($(N)+(-.084,0)$) {$N$};
  \filldraw[fill=ink,draw=white,line width=.45pt] (N) circle(1.7pt);
  \foreach \p in {A,QQ,K,DD,C,D,L,Q,B}
    \draw[black!27,line width=.35pt] ($(\p)+(0,-.115)$)--($(\p)+(0,-1.16)$);
  \foreach \n/\name in {1/Tetrahedron,2/Octahedron,3/Cube,4/Icosahedron,5/Dodecahedron}{
    \coordinate (row\n) at (0,{-.062-.20*\n});
    \draw[aux] (row\n)--++(2,0);
    \node[anchor=east,font=\small,xshift=-5pt] at (row\n) {\name};}
  \foreach \n/\pt/\count in {
    1/DD/3,1/B/1,
    2/A/1,2/C/4,2/B/1,
    3/A/1,3/DD/3,3/D/3,3/B/1,
    4/A/1,4/K/5,4/L/5,4/B/1,
    5/A/1,5/QQ/3,5/DD/6,5/D/6,5/Q/3,5/B/1}{
    \foreach \j in {1,...,\count}
      \filldraw[fill=black,draw=white,line width=.25pt]
         ($(\pt |- row\n)+(0,{.031*(\j-(\count+1)/2)})$) circle(1.49pt);}
\end{tikzpicture}
\end{adjustbox}
\caption{The two comparisons on one diameter. Above, the five edges have lengths \(AF,BE,BF,MB,NB\), with \(BX=NB\). Below, test at a vertex \(B\). On the tetrahedron \(AD\) becomes \(BD'\). Each dot is a vertex. Those in one column share a foot on \(AB\), whose reading gives the chance of yes. The points \(D',Q'\) are the reflections of \(D,Q\) in \(C\).}
\label{fig:all}
\end{minipage}\SolidAtCaption{\begin{tikzpicture}[baseline=(lastsolid.base),x=1pt,y=1pt,line cap=round,line join=round]
\begin{scope}[yshift=0pt]
\draw[black!41,line width=.36pt] (-14.0000,-43.2099)--(-14.0000,30.3338);
\draw[black!41,line width=.36pt] (42.0000,-43.2099)--(42.0000,-0.0000);
\draw[black!50,line width=.36pt,dash pattern=on 1.1pt off 1.2pt] (-14.0000,-37.2099)--(-14.0000,30.3338);
\draw[black!87,line width=.56pt] (42.0000,-0.0000)--(-14.0000,6.8761) (42.0000,-0.0000)--(-14.0000,-37.2099) (42.0000,-0.0000)--(-14.0000,30.3338) (-14.0000,6.8761)--(-14.0000,-37.2099) (-14.0000,6.8761)--(-14.0000,30.3338);
\filldraw[fill=black,draw=white,line width=.4pt] (42.0000,-0.0000) circle[radius=1.58pt] (-14.0000,6.8761) circle[radius=1.58pt] (-14.0000,-37.2099) circle[radius=1.58pt] (-14.0000,30.3338) circle[radius=1.58pt];
\draw[black!80,line width=.5pt] (-42.0000,-43.2099)--(42.0000,-43.2099);
\draw[black!80,line width=.5pt] (-42.0000,-41.9099)--(-42.0000,-44.5099) node[anchor=base,yshift=-8pt,inner sep=0pt,font=\fontsize{8}{9}\selectfont] {$A$};
\draw[black!80,line width=.5pt] (-14.0000,-41.9099)--(-14.0000,-44.5099) node[anchor=base,yshift=-8pt,inner sep=0pt,font=\fontsize{8}{9}\selectfont] {$D'$};
\draw[black!80,line width=.5pt] (42.0000,-41.9099)--(42.0000,-44.5099) node[anchor=base,yshift=-8pt,inner sep=0pt,font=\fontsize{8}{9}\selectfont] {$B$};
\node[font=\normalfont\footnotesize,anchor=base,inner sep=0pt] at (0.0000,-64.2099) {Tetrahedron};
\end{scope}
\begin{scope}[yshift=-123.35pt]
\draw[black!41,line width=.36pt] (-42.0000,-45.8296)--(-42.0000,0.0000);
\draw[black!41,line width=.36pt] (0.0000,-45.8296)--(0.0000,39.8296);
\draw[black!41,line width=.36pt] (42.0000,-45.8296)--(42.0000,0.0000);
\draw[black!50,line width=.36pt,dash pattern=on 1.1pt off 1.2pt] (42.0000,0.0000)--(0.0000,-13.3268) (0.0000,39.8296)--(0.0000,-13.3268) (0.0000,-39.8296)--(0.0000,-13.3268) (0.0000,-13.3268)--(-42.0000,0.0000);
\draw[black!87,line width=.56pt] (42.0000,0.0000)--(0.0000,13.3268) (42.0000,0.0000)--(0.0000,39.8296) (42.0000,0.0000)--(0.0000,-39.8296) (0.0000,13.3268)--(0.0000,39.8296) (0.0000,13.3268)--(0.0000,-39.8296) (0.0000,13.3268)--(-42.0000,0.0000) (0.0000,39.8296)--(-42.0000,0.0000) (0.0000,-39.8296)--(-42.0000,0.0000);
\filldraw[fill=black,draw=white,line width=.4pt] (42.0000,0.0000) circle[radius=1.58pt] (0.0000,13.3268) circle[radius=1.58pt] (0.0000,39.8296) circle[radius=1.58pt] (0.0000,-39.8296) circle[radius=1.58pt] (0.0000,-13.3268) circle[radius=1.58pt] (-42.0000,0.0000) circle[radius=1.58pt];
\draw[black!80,line width=.5pt] (-42.0000,-45.8296)--(42.0000,-45.8296);
\draw[black!80,line width=.5pt] (-42.0000,-44.5296)--(-42.0000,-47.1296) node[anchor=base,yshift=-8pt,inner sep=0pt,font=\fontsize{8}{9}\selectfont] {$A$};
\draw[black!80,line width=.5pt] (0.0000,-44.5296)--(0.0000,-47.1296) node[anchor=base,yshift=-8pt,inner sep=0pt,font=\fontsize{8}{9}\selectfont] {$C$};
\draw[black!80,line width=.5pt] (42.0000,-44.5296)--(42.0000,-47.1296) node[anchor=base,yshift=-8pt,inner sep=0pt,font=\fontsize{8}{9}\selectfont] {$B$};
\node[font=\normalfont\footnotesize,anchor=base,inner sep=0pt] at (0.0000,-66.8296) {Octahedron};
\end{scope}
\begin{scope}[yshift=-246.11pt]
\draw[black!41,line width=.36pt] (-42.0000,-42.7146)--(-42.0000,0.0000);
\draw[black!41,line width=.36pt] (-14.0000,-42.7146)--(-14.0000,31.2036);
\draw[black!41,line width=.36pt] (14.0000,-42.7146)--(14.0000,36.7146);
\draw[black!41,line width=.36pt] (42.0000,-42.7146)--(42.0000,-0.0000);
\draw[black!50,line width=.36pt,dash pattern=on 1.1pt off 1.2pt] (42.0000,-0.0000)--(14.0000,-5.5110) (14.0000,-5.5110)--(-14.0000,31.2036) (14.0000,-5.5110)--(-14.0000,-36.7146);
\draw[black!87,line width=.56pt] (42.0000,-0.0000)--(14.0000,36.7146) (42.0000,-0.0000)--(14.0000,-31.2036) (14.0000,36.7146)--(-14.0000,5.5110) (14.0000,36.7146)--(-14.0000,31.2036) (14.0000,-31.2036)--(-14.0000,5.5110) (14.0000,-31.2036)--(-14.0000,-36.7146) (-14.0000,5.5110)--(-42.0000,0.0000) (-14.0000,31.2036)--(-42.0000,0.0000) (-14.0000,-36.7146)--(-42.0000,0.0000);
\filldraw[fill=black,draw=white,line width=.4pt] (42.0000,-0.0000) circle[radius=1.58pt] (14.0000,36.7146) circle[radius=1.58pt] (14.0000,-31.2036) circle[radius=1.58pt] (-14.0000,5.5110) circle[radius=1.58pt] (14.0000,-5.5110) circle[radius=1.58pt] (-14.0000,31.2036) circle[radius=1.58pt] (-14.0000,-36.7146) circle[radius=1.58pt] (-42.0000,0.0000) circle[radius=1.58pt];
\draw[black!80,line width=.5pt] (-42.0000,-42.7146)--(42.0000,-42.7146);
\draw[black!80,line width=.5pt] (-42.0000,-41.4146)--(-42.0000,-44.0146) node[anchor=base,yshift=-8pt,inner sep=0pt,font=\fontsize{8}{9}\selectfont] {$A$};
\draw[black!80,line width=.5pt] (-14.0000,-41.4146)--(-14.0000,-44.0146) node[anchor=base,yshift=-8pt,inner sep=0pt,font=\fontsize{8}{9}\selectfont] {$D'$};
\draw[black!80,line width=.5pt] (14.0000,-41.4146)--(14.0000,-44.0146) node[anchor=base,yshift=-8pt,inner sep=0pt,font=\fontsize{8}{9}\selectfont] {$D$};
\draw[black!80,line width=.5pt] (42.0000,-41.4146)--(42.0000,-44.0146) node[anchor=base,yshift=-8pt,inner sep=0pt,font=\fontsize{8}{9}\selectfont] {$B$};
\node[font=\normalfont\footnotesize,anchor=base,inner sep=0pt] at (0.0000,-63.7146) {Cube};
\end{scope}
\begin{scope}[yshift=-364.78pt]
\draw[black!41,line width=.36pt] (-42.0000,-41.7273)--(-42.0000,-0.0000);
\draw[black!41,line width=.36pt] (-18.7830,-41.7273)--(-18.7830,35.7273);
\draw[black!41,line width=.36pt] (18.7830,-41.7273)--(18.7830,35.7273);
\draw[black!41,line width=.36pt] (42.0000,-41.7273)--(42.0000,0.0000);
\draw[black!50,line width=.36pt,dash pattern=on 1.1pt off 1.2pt] (42.0000,0.0000)--(18.7830,-22.0807) (42.0000,0.0000)--(18.7830,22.0807) (18.7830,35.7273)--(18.7830,22.0807) (-18.7830,35.7273)--(18.7830,22.0807) (-18.7830,35.7273)--(-18.7830,-0.0000) (18.7830,-22.0807)--(18.7830,-35.7273) (18.7830,-22.0807)--(18.7830,22.0807) (18.7830,-22.0807)--(-18.7830,-35.7273) (18.7830,-22.0807)--(-18.7830,-0.0000) (18.7830,22.0807)--(-18.7830,-0.0000) (-42.0000,-0.0000)--(-18.7830,-0.0000) (-18.7830,-35.7273)--(-18.7830,-0.0000);
\draw[black!87,line width=.56pt] (42.0000,0.0000)--(18.7830,35.7273) (42.0000,0.0000)--(18.7830,0.0000) (42.0000,0.0000)--(18.7830,-35.7273) (18.7830,35.7273)--(18.7830,0.0000) (18.7830,35.7273)--(-18.7830,35.7273) (18.7830,35.7273)--(-18.7830,22.0807) (18.7830,0.0000)--(-18.7830,-22.0807) (18.7830,0.0000)--(18.7830,-35.7273) (18.7830,0.0000)--(-18.7830,22.0807) (-18.7830,35.7273)--(-18.7830,22.0807) (-18.7830,35.7273)--(-42.0000,-0.0000) (-18.7830,-22.0807)--(18.7830,-35.7273) (-18.7830,-22.0807)--(-18.7830,22.0807) (-18.7830,-22.0807)--(-42.0000,-0.0000) (-18.7830,-22.0807)--(-18.7830,-35.7273) (18.7830,-35.7273)--(-18.7830,-35.7273) (-18.7830,22.0807)--(-42.0000,-0.0000) (-42.0000,-0.0000)--(-18.7830,-35.7273);
\filldraw[fill=black,draw=white,line width=.4pt] (42.0000,0.0000) circle[radius=1.58pt] (18.7830,35.7273) circle[radius=1.58pt] (18.7830,0.0000) circle[radius=1.58pt] (-18.7830,35.7273) circle[radius=1.58pt] (-18.7830,-22.0807) circle[radius=1.58pt] (18.7830,-22.0807) circle[radius=1.58pt] (18.7830,-35.7273) circle[radius=1.58pt] (18.7830,22.0807) circle[radius=1.58pt] (-18.7830,22.0807) circle[radius=1.58pt] (-42.0000,-0.0000) circle[radius=1.58pt] (-18.7830,-35.7273) circle[radius=1.58pt] (-18.7830,-0.0000) circle[radius=1.58pt];
\draw[black!80,line width=.5pt] (-42.0000,-41.7273)--(42.0000,-41.7273);
\draw[black!80,line width=.5pt] (-42.0000,-40.4273)--(-42.0000,-43.0273) node[anchor=base,yshift=-8pt,inner sep=0pt,font=\fontsize{8}{9}\selectfont] {$A$};
\draw[black!80,line width=.5pt] (-18.7830,-40.4273)--(-18.7830,-43.0273) node[anchor=base,yshift=-8pt,inner sep=0pt,font=\fontsize{8}{9}\selectfont] {$K$};
\draw[black!80,line width=.5pt] (18.7830,-40.4273)--(18.7830,-43.0273) node[anchor=base,yshift=-8pt,inner sep=0pt,font=\fontsize{8}{9}\selectfont] {$L$};
\draw[black!80,line width=.5pt] (42.0000,-40.4273)--(42.0000,-43.0273) node[anchor=base,yshift=-8pt,inner sep=0pt,font=\fontsize{8}{9}\selectfont] {$B$};
\node[font=\normalfont\footnotesize,anchor=base,inner sep=0pt] at (0.0000,-62.7273) {Icosahedron};
\end{scope}
\begin{scope}[yshift=-486.04pt]
\draw[black!41,line width=.36pt] (-42.0000,-45.2572)--(-42.0000,0.0000);
\draw[black!41,line width=.36pt] (-31.3050,-45.2572)--(-31.3050,24.1902);
\draw[black!41,line width=.36pt] (-14.0000,-45.2572)--(-14.0000,39.2572);
\draw[black!41,line width=.36pt] (14.0000,-45.2572)--(14.0000,39.2126);
\draw[black!41,line width=.36pt] (31.3050,-45.2572)--(31.3050,24.3068);
\draw[black!41,line width=.36pt] (42.0000,-45.2572)--(42.0000,-0.0000);
\draw[black!50,line width=.36pt,dash pattern=on 1.1pt off 1.2pt] (14.0000,-14.8337)--(31.3050,-24.1902) (14.0000,-14.8337)--(-14.0000,-24.1181) (14.0000,-14.8337)--(14.0000,15.1391) (-14.0000,24.3790)--(-14.0000,39.2572) (-14.0000,24.3790)--(14.0000,15.1391) (-14.0000,24.3790)--(-31.3050,0.1167) (-14.0000,-39.2126)--(-14.0000,-24.1181) (-42.0000,0.0000)--(-31.3050,0.1167) (31.3050,24.3068)--(14.0000,15.1391) (-14.0000,-24.1181)--(-31.3050,0.1167);
\draw[black!87,line width=.56pt] (42.0000,-0.0000)--(31.3050,-24.1902) (42.0000,-0.0000)--(31.3050,24.3068) (42.0000,-0.0000)--(31.3050,-0.1167) (14.0000,39.2126)--(31.3050,24.3068) (14.0000,39.2126)--(-14.0000,39.2572) (14.0000,39.2126)--(14.0000,24.1181) (14.0000,-24.3790)--(31.3050,-0.1167) (14.0000,-24.3790)--(-14.0000,-15.1391) (14.0000,-24.3790)--(14.0000,-39.2572) (-14.0000,14.8337)--(-14.0000,-15.1391) (-14.0000,14.8337)--(14.0000,24.1181) (-14.0000,14.8337)--(-31.3050,24.1902) (-14.0000,-39.2126)--(14.0000,-39.2572) (-14.0000,-39.2126)--(-31.3050,-24.3068) (-42.0000,0.0000)--(-31.3050,24.1902) (-42.0000,0.0000)--(-31.3050,-24.3068) (31.3050,-24.1902)--(14.0000,-39.2572) (31.3050,-0.1167)--(14.0000,24.1181) (-14.0000,39.2572)--(-31.3050,24.1902) (-14.0000,-15.1391)--(-31.3050,-24.3068);
\filldraw[fill=black,draw=white,line width=.4pt] (42.0000,-0.0000) circle[radius=1.58pt] (14.0000,39.2126) circle[radius=1.58pt] (14.0000,-24.3790) circle[radius=1.58pt] (-14.0000,14.8337) circle[radius=1.58pt] (14.0000,-14.8337) circle[radius=1.58pt] (-14.0000,24.3790) circle[radius=1.58pt] (-14.0000,-39.2126) circle[radius=1.58pt] (-42.0000,0.0000) circle[radius=1.58pt] (31.3050,-24.1902) circle[radius=1.58pt] (31.3050,24.3068) circle[radius=1.58pt] (31.3050,-0.1167) circle[radius=1.58pt] (-14.0000,39.2572) circle[radius=1.58pt] (-14.0000,-15.1391) circle[radius=1.58pt] (-14.0000,-24.1181) circle[radius=1.58pt] (14.0000,-39.2572) circle[radius=1.58pt] (14.0000,15.1391) circle[radius=1.58pt] (14.0000,24.1181) circle[radius=1.58pt] (-31.3050,24.1902) circle[radius=1.58pt] (-31.3050,-24.3068) circle[radius=1.58pt] (-31.3050,0.1167) circle[radius=1.58pt];
\draw[black!80,line width=.5pt] (-42.0000,-45.2572)--(42.0000,-45.2572);
\draw[black!80,line width=.5pt] (-42.0000,-43.9572)--(-42.0000,-46.5572) node[anchor=base,yshift=-8pt,inner sep=0pt,font=\fontsize{8}{9}\selectfont] {$A$};
\draw[black!80,line width=.5pt] (-31.3050,-43.9572)--(-31.3050,-46.5572) node[anchor=base,yshift=-8pt,inner sep=0pt,font=\fontsize{8}{9}\selectfont] {$Q'$};
\draw[black!80,line width=.5pt] (-14.0000,-43.9572)--(-14.0000,-46.5572) node[anchor=base,yshift=-8pt,inner sep=0pt,font=\fontsize{8}{9}\selectfont] {$D'$};
\draw[black!80,line width=.5pt] (14.0000,-43.9572)--(14.0000,-46.5572) node[anchor=base,yshift=-8pt,inner sep=0pt,font=\fontsize{8}{9}\selectfont] {$D$};
\draw[black!80,line width=.5pt] (31.3050,-43.9572)--(31.3050,-46.5572) node[anchor=base,yshift=-8pt,inner sep=0pt,font=\fontsize{8}{9}\selectfont] {$Q$};
\draw[black!80,line width=.5pt] (42.0000,-43.9572)--(42.0000,-46.5572) node[anchor=base,yshift=-8pt,inner sep=0pt,font=\fontsize{8}{9}\selectfont] {$B$};
\node[font=\normalfont\footnotesize,anchor=base,inner sep=0pt] (lastsolid) at (0.0000,-67.6572) {Dodecahedron};
\end{scope}
\end{tikzpicture}
 \unskip}
\end{figure}
 \clearpage
\Needspace{14\baselineskip}
\section{Three chances in a triangle}\label{sec:qutrit}
In the last row of Figure~\ref{fig:all} the six dots in the column under \(D\) give the same chance at \(B\). Were it zero, one yes would exclude all six. On a sphere only the opposite pole gives zero.

The points of the complex projective plane are called \emph{rays}. Each line is a sphere. Two distinct rays \(X,B\) lie on just one. Assume Postulates~\ref{st:3} and~\ref{st:4} on each sphere. Then \(p(X,B)\) is the reading on the diameter ending at \(B\) by Theorem~\ref{st:6}. The poles opposite \(B\) on all the spheres through it fill another sphere. A yes at \(B\) rules out the whole of it.\cite{Line}

Choose a ray \(A\). Draw a diameter \(BC\) of the sphere that a yes at \(A\) rules out. Each pair among \(A,B,C\) is opposite on its own sphere. The geometry of the plane gives two rules, proved in the shaded notes. First, for every ray \(X\),
\[
 a=p(X,A),\qquad b=p(X,B),\qquad c=p(X,C),\qquad a+b+c=1 .
\]
Second, on the sphere through \(B,C\) a test aimed off the sphere gives the readings on one diameter multiplied by its greatest chance of yes there.

Given \(X\), independent tests at \(A,B,C\), one per copy, all answer yes with chance \(abc\). A uniform choice of ray is unchanged by any motion preserving the chances \(p(X,B)\).

\begin{modern}
A qutrit has three basis states. Its pure states are rays, the lines through the origin in \(\mathbb C^3\). Any two distinct rays \(X,B\) span a complex plane whose rays form a Bloch sphere. On this sphere Theorem~\ref{st:6} gives \(p(X,B)=|\braket BX|^2\). In the full space the projector for no, \(I-P_B\), has rank two. A yes at \(B\) rules out the plane perpendicular to \(B\).
\par\smallskip
For a regular solid on one Bloch sphere Theorem~\ref{st:30} holds if the uniform source and the tests stay there too. A test at the ray perpendicular to its plane gives yes with chance zero on the solid and \(1/3\) for a uniform pure qutrit. Here uniform means invariant under every unitary change of basis.
\par\smallskip
In an orthonormal basis \(A,B,C\), the three outcome probabilities, or populations, of \(X\) are
\[
 a=|\braket AX|^2,\qquad b=|\braket BX|^2,\qquad c=|\braket CX|^2,\qquad a+b+c=1 .
\]
Their sum is the squared norm of \(\ket X\). The test at \(A\) groups the last two outcomes as no.
\end{modern}

\Needspace{10\baselineskip}
\leannote{route}{\leandecl{population_law}, \leandecl{lengths_law}, \leandecl{area_fractions}, \leandecl{equilateral_law}, \leandecl{population_tail}, \leandecl{repeated_haar}, \leandecl{basis_haar}, \leandecl{fixed_cut_moments}. Cone volumes and plane integrals give the law and its moments.}
\begin{proposition}[Two cuts of a segment]\label{st:32}
Draw an equilateral triangle \(ABC\) and place \(T\) in it so that the three triangles \(TBC,TCA,TAB\) take the fractions \(a,b,c\) of its area. For a ray chosen uniformly, \(T\) is uniform by area on this triangle of probabilities, so the chance that \(a\ge t\) is \((1-t)^2\) for \(0\le t\le1\). Two independent uniform cuts of a unit segment give the same three chances as the lengths of its successive parts. Use one pair of cuts for all copies. Averaged over the cuts, the chance that all \(k\) tests at \(A\) answer yes is \(2/((k+1)(k+2))\), and the chance that three tests at \(A,B,C\) in turn all answer yes is \(1/60\).
\end{proposition}
\begin{modern}
The squared moduli of the three amplitudes of a uniformly chosen complex unit vector are uniform on this triangle, the probability simplex.
\end{modern}
\begin{figure}[!ht]\centering
\begin{adjustbox}{max width=\linewidth}
\begin{tikzpicture}[scale=.92]
  \coordinate (A) at (2.1,{2.1*sqrt(3)});
  \coordinate (B) at (0,0); \coordinate (C) at (4.2,0);
  \coordinate (T) at (1.75,{1.05*sqrt(3)});
  \coordinate (D) at ($(A)!.5!(B)$);
  \coordinate (E) at ($(A)!.5!(C)$);
  \fill[black!7](B)--(C)--(T)--cycle;
  \draw[edge](A)--(B)--(C)--cycle;
  \draw[edge](A)--(T)--(B) (T)--(C);
  \draw[hidden](D)--(E) (T)--(.7,0);
  \fill (.7,0) circle(1.25pt) (D) circle(1.25pt);
  \mydot[above]{A}{A}\mydot[below left]{B}{B}\mydot[below right]{C}{C}
  \mydot[left=1pt]{D}{D}\mydot[right=1pt]{E}{E}\mydot[above right,xshift=3pt,yshift=1.2pt]{T}{T}
  \node at (2,.68) {$a$}; \node at (2.68,1.45) {$b$}; \node at (1.29,1.57) {$c$};
  \begin{scope}[shift={(5.68,.13)}]
    \coordinate (P) at (1.65,2.75);
    \coordinate (X) at (0,0); \coordinate (Y) at (0,3.3); \coordinate (Z) at (3.3,3.3);
    \fill[black!7] (X)--(Y)--(P)--cycle;
    \draw[aux] (X)--(3.3,0)--(Z);
    \draw[edge] (X)--(Y)--(Z)--cycle;
    \draw[edge] (X)--(P)--(Y) (P)--(Z);
    \draw[hidden] (0,2.75)--(P)--(1.65,3.3);
    \draw[aux] (P)--(1.65,0);
    \fill (0,2.75) circle(1.22pt) (1.65,0) circle(1.22pt) (1.65,3.3) circle(1.22pt);
    \mydot[above]{Y}{B}\mydot[above]{Z}{A}\mydot[below left]{X}{C}
    \mydot[right=2pt,yshift=-4pt]{P}{T}
    \node[lab,left] at (0,2.75) {$K$};
    \node[lab,below] at (1.65,0) {$J$};
    \node[lab] at (.51,1.68) {$a$};
    \node[lab] at (1.36,1.81) {$b$};
    \node[lab] at (1.27,3.08) {$c$};
  \end{scope}
  \begin{scope}[shift={(9.9,.23)},xscale=.72]
  \coordinate (F) at (0,2.6); \coordinate (G) at (7.8,2.6);
  \coordinate (J) at (3.9,2.6); \coordinate (K) at (6.5,2.6);
  \draw[edge](F)--(G); \draw[focus](F)--(J);
  \foreach \p in {F,J,K,G}{
    \draw[edge](\p)++(0,-.115)--++(0,.23);
    \node[lab,above=3pt] at (\p) {$\p$};}
  \foreach \p/\x in {a/1.95,b/5.2,c/7.15}
    \node at (\x,2.24) {$\p$};
  \draw[hidden](J)--(3.9,.56) (K)--(6.5,.56);
  \draw[aux](0,.56)--(7.8,.56);
  \foreach \x/\p in {1.35/R,5.08/S,7.15/U}{
    \fill (\x,.56) circle(1.5pt);
    \node[lab,below] at (\x,.42) {$\p$};}
  \foreach \x/\p in {0/F,3.9/J,6.5/K,7.8/G}{
    \draw[edge](\x,.45)--(\x,.67);
    \node[lab,below] at (\x,.42) {$\p$};}
  \end{scope}
\end{tikzpicture}
\end{adjustbox}
\caption{The three areas in each triangle give the same fractions as \(FJ,JK,KG\) on the line, here \(1/2,1/3,1/6\). The marks \(R,S,U\) give yes at \(A,B,C\) respectively.}
\label{fig:cuts}
\end{figure}

\begin{proof}
For any such triple \(A,B,C\), a uniform choice of ray gives \(T\) uniform by area, by \.Zyczkowski and Sommers.\cite{ZS} The area of \(TBC\) is proportional to the height of \(T\) above \(BC\). Thus the region with \(a\ge t\) is a similar triangle at \(A\) with sides \(1-t\) times as long. Its area fraction is \((1-t)^2\). For \(t=1/2\) this triangle is \(ADE\) in Figure~\ref{fig:cuts}, where \(D\) and \(E\) bisect \(AB\) and \(AC\).

\Needspace{5\baselineskip}
Name the cuts \(J,K\) in order from \(F\). Plot the two draws in the square, one across and one up from \(C\). Fold along \(CA\). Both halves now cover \(ABC\) uniformly, with \(J\) across and \(K\) up. In either triangle mark off from \(B\) the fractions \(FJ/FG\) along \(BA\) and \(KG/FG\) along \(BC\). Complete the parallelogram to get \(T\). However fine the grid, equal squares give equal rhombi and halves along \(CA\) give halves. Thus \(T\) stays uniform. The heights above \(BC,BA\) as fractions of the altitudes give \(a,c\), leaving \(b\). See Pyke on spacings.\cite{Pyke}

Give each test an independent uniform mark on \(FG\), independent of the cuts. Answer yes at \(A\) on \(FJ\), at \(B\) on \(JK\) and at \(C\) on \(KG\). All \(k\) tests at \(A\) give yes if both cuts follow all marks. Each pair of places for the cuts has chance \(1/\binom{k+2}{2}\) (Corollary~\ref{st:15}).

For yes at \(A,B,C\) in turn, fixed cuts give chance \(abc\), here \(1/36\).
The required order is \(R,J,S,K,U\), as drawn. Either cut can be \(J\), so the average is \(2/5!=1/60\).
\end{proof}

\Needspace{20\baselineskip}
The cuts give the chances at \(A,B,C\) alone. The equator between \(B,C\) gives just one mark in \(ABC\). The next comparison works wherever each triangle starts on its equator.

\leannote{route}{\leandecl{hesse_overlap}, \leandecl{hesse_midpoint}, \leandecl{hesse_average}. For the Hesse rays. Traces give the average state.}
\begin{construction}[Three equilateral triangles]\label{st:33}
Take \(B,C\) as the poles of the sphere through them and inscribe an equilateral triangle \(L_0L_1L_2\) in its equator. Do the same with the ordered pairs \(C,A\) and \(A,B\), obtaining \(M_0M_1M_2\) and \(N_0N_1N_2\). The nine Hesse rays form three such triangles. A test at any one of them answers yes with probability \(1/4\) on each of the other eight. In the triangle of probabilities all nine occupy the three midpoints \(L,M,N\). A uniform choice among the nine gives every test on one copy the same chance of yes as a uniform choice among \(A,B,C\).
\end{construction}
\begin{modern}
In Hughston and Salamon's construction the three equilateral triangles, or trines, of qubit states can turn independently on their equators.\cite{Midpoint} For the Hesse rays used in Appendix~\ref{app:orders}, fix unit vectors on the basis rays. Start each triangle at the normalized difference of its two vectors. With \(\omega=e^{2\pi i/3}\) and \(j=0,1,2\), the rays are represented by
\[
 \ket{L_j}=\frac{\ket B-\omega^j\ket C}{\sqrt2},\qquad
 \ket{M_j}=\frac{\ket C-\omega^j\ket A}{\sqrt2},\qquad
 \ket{N_j}=\frac{\ket A-\omega^j\ket B}{\sqrt2}.
\]
These are Zhu's cyclic shifts and phase changes for the Hesse configuration.\cite{Zhu} A turn through a third of the circle changes the relative phase and leaves the two nonzero basis probabilities fixed. A binary test uses \(P_X\) and its complement. The nine effects \(P_X/3\) form one measurement in dimension \(s=3\), the Hesse caltrop. In the real space of Hermitian matrices with inner product \(\Tr(RS)\), the nine projectors are unit vectors with mutual inner product \(1/4\). Compare Baez and Pumpl\"un's trace form.\cite{TraceForm}
\end{modern}

\begin{figure}[!ht]
\centering
\begin{adjustbox}{max width=\linewidth}
\begin{tikzpicture}
  \foreach \dx/\p/\u/\v in {0/L/B/C,3.28/M/C/A,6.56/N/A/B}{
    \begin{scope}[shift={(\dx,0)}]
      \draw[aux] (0,0) circle(1.12);
      \draw[edge] (180:1.12)--(300:1.12)--(60:1.12)--cycle;
      \draw[aux](180:1.12)--(0,0)--(300:1.12) (0,0)--(60:1.12);
      \fill (0,0) circle(.85pt);
      \foreach \a in {180,300,60} \fill (\a:1.12) circle (1.25pt);
      \node[lab,left=2pt] at (180:1.12) {$\p_0$};
      \foreach \j/\a in {1/300,2/60}
        \node[lab] at (\a:1.50) {$\p_{\j}$};
      \node[lab] at (0,-1.68) {$\u,\v$};
    \end{scope}}
  \begin{scope}[shift={(10.7,-.24)}]
    \coordinate(A) at (0,{sqrt(3)}); \coordinate(B) at (-1.5,{-sqrt(3)/2});
    \coordinate(C) at (1.5,{-sqrt(3)/2});
    \coordinate(L) at ($(B)!.5!(C)$);
    \coordinate(M) at ($(C)!.5!(A)$);
    \coordinate(N) at ($(A)!.5!(B)$);
    \draw[edge](A)--(B)--(C)--cycle;
    \draw[hidden](L)--(M)--(N)--cycle;
    \mydot[above]{A}{A}\mydot[below left]{B}{B}\mydot[below right]{C}{C}
    \foreach \p in {L,M,N} \fill (\p) circle(1.8pt);
    \node[lab,below=1pt] at (L) {$L$};\node[lab,right=1pt] at (M) {$M$};
    \node[lab,left=1pt] at (N) {$N$};
  \end{scope}
\end{tikzpicture}
\end{adjustbox}
\caption{View each equator from its first pole. Each side of the triangle at right gives the diameter scale of one sphere. The three rays \(L_j\) all give the midpoint \(L\). A yes at \(A\) rules out all three.}
\label{fig:three-trines}
\end{figure}

\begin{proof}
On the equator between \(B\) and \(C\), each \(L_j\) gives yes at \(A,B,C\) with chances \(0,1/2,1/2\), hence the mark \(L\) in Figure~\ref{fig:three-trines}. Cycling the letters gives \(M\) and \(N\).

On one equator the square on a side of the equilateral triangle is \(3/4\) of the square on the diameter. This gives \(3/4\) for no by Theorem~\ref{st:6}, leaving \(1/4\) for yes.

To test \(L_i\) at \(M_j\) use the second rule. The test pole \(M_j\) lies off the sphere through \(B,C\). Which diameter shall we use and by what factor shall we multiply its readings?

\noindent\begin{minipage}[c]{.707\linewidth}
Ray and test pole may exchange places (Construction~\ref{st:7}). So the test at \(M_j\) reads zero at \(B\) and half at \(C\). The zero puts the pole at \(C\) and the half sets the scale. Drop the perpendicular from \(L_i\). The midpoint reads \(1/4\). The other pairs work alike.
\end{minipage}\hfill
\begin{minipage}[c]{.276\linewidth}\centering
\begin{tikzpicture}
  \coordinate (B) at (-1.22,0); \coordinate (C) at (1.22,0);
  \coordinate (L) at (0,1.22);
  \draw[aux] (B) arc(180:0:1.22);
  \draw[hidden] (L)--(0,0);
  \draw[edge] (B)--(C);
  \draw[focus] (B)--(0,0);
  \mydot[above left=1pt]{B}{B}\mydot[above right=1pt]{C}{C}
  \mydot[above]{L}{L_i}
  \foreach \x/\t in {-1.22/0,0/{1/4},1.22/{1/2}}{
    \draw[edge] (\x,-.07)--(\x,.07);
    \node[lab,below=2pt] at (\x,0) {$\t$};}
\end{tikzpicture}
\end{minipage}
\par

\Needspace{4\baselineskip}
Each triangle balances at the centre, so its mean reading on any diameter is one half, as for a fair choice between the poles. A test from outside multiplies both means by the same factor. Each pole occurs twice, so \(A,B,C\) have equal weight.
\end{proof}

\begin{modern}
For \(X\) on the Bloch sphere through \(B,C\), project the unit vector of the test ray \(Y\) orthogonally onto the complex plane spanned by \(\ket B,\ket C\). If the projection \(w\) is zero, \(p(X,Y)=0\) throughout. Otherwise put \(\ket Z=w/\|w\|\). Then
\[
  p(X,Y)=|\braket{w}{X}|^2=\|w\|^2 p(X,Z),
\]
with maximum \(\|w\|^2\) at \(Z\). For \(Y=M_j\) only the component along \(C\) remains, of length \(1/\sqrt2\). Thus \(Z=C\) and the factor is \(1/2\).
\par\smallskip
Each triangle balances at the centre of its Bloch sphere and gives the same average state as a fair choice between the poles. Each pole occurs twice, so the nine projectors sum to three times the identity. Their equal mixture gives the same average state as a uniform choice among \(A,B,C\).
\par\smallskip
Suppose a linear combination of the nine projectors vanishes. Taking its inner product with any one of them gives that coefficient plus a quarter of the sum of the others. Subtracting any two such equations shows that all coefficients are equal, and hence zero. The nine projectors thus span the space of Hermitian matrices and the nine outcome probabilities determine the state.
\par\smallskip
The nine projectors form a regular simplex in the eight-dimensional affine space of trace-one Hermitian matrices. Their pairwise inner product is \(1/4\), compared with \(1/3\) for the four projectors of the tetrahedron in Example~\ref{st:22}.
\end{modern}

The three Hesse rays over \(L\) give \(0,1/2,1/2\) at \(A,B,C\). Turn the test to \(L_0\) and it answers yes with certainty for \(L_0\) and with chance \(1/4\) for \(L_1\) and \(L_2\).

\Needspace{22\baselineskip}
\begin{example}[When all three tests answer yes]\label{st:34}
Choose one of the nine Hesse rays uniformly. Every test on one copy and every pair on two copies give the same probabilities as for a ray chosen uniformly. With three tests at one Hesse ray, the chance that all answer yes is \(1/8\) against \(1/10\). At \(A,B,C\) in turn the chances are zero and \(1/60\).
\end{example}
\begin{modern}
The tetrahedron and the Hesse ensemble are complex projective \(2\)-designs. In each row \(B'\) is any ray of the ensemble \(V\), and \(U_s\) is uniform in that dimension. Definition~\ref{st:16} extends to qutrits with the same separate binary tests, \(d\) being the first change and \(e\) the least number of tests for exclusion.
\[
\setlength{\arraycolsep}{6pt}
\begin{array}{@{}lccccc@{}}
 \toprule
 \text{Ensemble }V&q_2(V,B')=q_2(U_s,B')&q_3(V,B')&q_3(U_s,B')&d&e\\
 \midrule
 \text{Tetrahedron, qubit}&1/3&5/18&1/4&3&4\\
 \text{Hesse, qutrit}&1/6&1/8&1/10&3&3\\
 \bottomrule
\end{array}
\]
For the Hesse ensemble \(V\) the excess at \(B'\) is \(1/40\). For yes at each basis ray in order, put the effect \(M=P_A\otimes P_B\otimes P_C\). Then
\[
 \rho_1(V)=I/3,\qquad \rho_2(V)=\rho_2(U_3),\qquad
 \Tr(\rho_3(V)M)=0,\qquad \Tr(\rho_3(U_3)M)=\frac1{60}.
\]
\end{modern}

\begin{proof}
A test at \(X\) on a uniform choice among \(A,B,C\) gives yes with chance \((a+b+c)/3=1/3\), since ray and test pole can exchange places. By Construction~\ref{st:33} the nine rays give the same chance. For a ray chosen uniformly, Proposition~\ref{st:32} gives \(1/3,1/6,1/10\) for yes on one, two or three tests at \(A\), hence by symmetry at any pole.

Aim the tests at one Hesse ray. A yes is certain there and has chance \(1/4\) at each of the other eight. For yes on two or three tests the chances are
\[
 \frac{1+8(1/4)^2}{9}=\frac16,\qquad
 \frac{1+8(1/4)^3}{9}=\frac18.
\]
Thus \(p(X,Y)^2\) has mean \(1/6\) over the \(81\) ordered pairs, including equal pairs. By Roy and Scott the excess over \(1/6\) is a sum of squares, as in Lemma~\ref{st:25}. Its vanishing gives agreement for two yes answers however aimed.\cite{HesseTwo} The single chances then give the other records by subtraction. One or two answers cannot exclude the nine rays.

For yes three times at one Hesse ray the chances differ, \(1/8\) against \(1/10\). At \(A,B,C\) in turn the same answers give exclusion. Each mark \(L,M,N\) lies on a side, so one area fraction is zero and \(abc\) vanishes.\cite{Bases} Proposition~\ref{st:32} gives \(1/60\) for the uniform source.
\end{proof}

\begin{modern}
For \(s=3,k=2\) the symmetric subspace has dimension \(m=\binom{3+2-1}{2}=6\) (Theorem~\ref{st:26}, quantum note). Put \(D_2=\rho_2(V)-\rho_2(U_3)\). For independent \(X,Y\) drawn from \(V\), Roy and Scott give
\[
 \E_{X,Y\sim V}|\braket YX|^4-\tfrac16=\Tr(D_2^2)=\sum_{i,j}|(D_2)_{ij}|^2 .
\]
The left side vanishes, so \(D_2=0\) and the difference \(\Tr(D_2 F)\) is zero for every two-copy effect \(F\).

\par\smallskip

The chance \(1/60\) is for one order. Measure each copy in the same basis \(A,B,C\), keeping all three outcomes. The six orders in which every letter occurs once are disjoint, each with chance \(abc\) at a fixed ray. Together they give zero on the nine rays and \(6/60=1/10\) on the uniform source. This is best possible for a separable effect. A joint test doubles the chance to \(1/5\) (Theorem~\ref{st:35}).
\end{modern}
 \Needspace{14\baselineskip}
\section{Six points over one mark}\label{sec:discussion}
Return to the bottom row of Figure~\ref{fig:all}. Six vertices of the dodecahedron have the same foot \(D\) on the diameter. Each gives yes at \(B\) with probability \(2/3\). Together they contribute
\[
       \frac{6}{20}\left(\frac{2}{3}\right)^k
\]
to the chance that all \(k\) tests at \(B\) answer yes. Turn the test as we may, a no rules out only its pole and a yes only the opposite pole. The first change comes at six copies and exclusion takes twenty.

Compare any \(N\ge3\) distinct points of positive weight with the uniform sphere. The first change comes before exclusion. Compare the equally likely vertices of a regular polygon with its uniform great circle and the two come together (Theorem~\ref{st:21}).

The three Hesse rays over \(L\) in Figure~\ref{fig:three-trines} agree at \(A\). Their chance of yes is the area of \(LBC\) divided by that of \(ABC\). Since \(L\) lies on \(BC\), the triangle \(LBC\) has height zero and hence area zero. One yes at \(A\) rules out all three rays. A yes at \(B\) rules out the three over \(M\), and a yes at \(C\) the three over \(N\). With three copies a probability first changes, and one record already rules out all nine.
 \appendix
\Needspace{17\baselineskip}
\section{How often can three copies rule out the nine rays?}\label{app:orders}
This appendix is quantum throughout. Allow any measurement on the three copies of Example~\ref{st:34}. Choose in advance the event that will count as evidence for the uniform source. Its \emph{acceptance effect} \(0\le E\le I\) acts on the full tensor product. It is \emph{separable} if it is a sum of tensor products of positive operators, one on each copy.

\leannote{route}{\leandecl{sharp_rates}, \leandecl{factor_bound}. A determinant identity replaces the classification of the four factorizations.}
\begin{theorem}[Three copies]\label{st:35}
Require zero probability of acceptance on three identical copies of each Hesse ray. On three copies of a single pure qutrit drawn uniformly, the greatest probability of acceptance is \(1/10\) for a separable effect and \(1/5\) for a joint measurement. The first value is attained by measuring each copy in the basis \(A,B,C\) and accepting all six orders in which the three results differ.
\end{theorem}

\begin{proof}
Write \(E=\sum_u\ket{u}\!\bra{u}\), absorbing weights into the vectors. For a unit vector \((x,y,z)\) in the given basis put \(v=(x,y,z)^{\otimes3}\). The chance of acceptance is \(\langle v,Ev\rangle=\sum_u|\braket{u}{v}|^2\), zero at a Hesse ray only if every term is. Each amplitude is a homogeneous cubic vanishing at all nine points.

On \(x=0\) it vanishes at the three zeros of \(y^3+z^3\), so is a multiple of that polynomial there. The three such restrictions remove all terms in exactly two variables and equate the coefficients of the pure cubes, leaving
\[
             a(x^3+y^3+z^3)+bxyz .
\]
The nonzero cubics up to scale form the Hesse pencil.\cite{Pencil} Since \(v\) is symmetric, only the symmetric projection of \(u\) enters. Each coefficient equals the conjugate entry of that projection times the number of distinct orders of its indices. Thus each symmetric projection lies in the plane with orthonormal basis
\[
 D=\frac{\ket{AAA}+\ket{BBB}+\ket{CCC}}{\sqrt3},\qquad
 S=\frac{1}{\sqrt6}\sum_{\pi}\ket{\pi(ABC)},
\]
where the sum runs over all six orders. Independent coordinate phases cancel the mixed terms on averaging, including that between \(D\) and \(S\). Their mean squared amplitudes are \(\E|x|^6=1/10\) and \(6\E|xyz|^2=6/60\) by Proposition~\ref{st:32}.

\Needspace{4\baselineskip}
Let \(P\) project onto the plane of \(D,S\). Each \(u\) therefore contributes \(\|Pu\|^2/10\) to the mean acceptance. Summing gives \(\Tr(PE)/10\le 2/10\), since \(P\) has rank two and \(E\le I\). Taking \(E=P\) attains \(1/5\), as in the support condition of Rudolph, Spekkens, and Turner.\cite{Support} The projector of Gross, Nezami, and Walter adds the alternating line, perpendicular to \(v\), so gives the same test on identical copies. Fan and Luan give its uniform mean, here \(1/5\).\cite{Clifford}

For a separable effect the vectors \(u\) may all be chosen as products, so each nonzero cubic splits into three linear factors. The four such cubics up to scale give the four triangles of the pencil described by Bengtsson.\cite{Triangles} One is \(xyz\). For \(a\ne0\) write the cubic up to scale as \(x^3+y^3+z^3-3txyz\). Two of the lines meet at a singular point, where
\[
                  x^2=tyz,\qquad y^2=tzx,\qquad z^2=txy .
\]
No coordinate can vanish there. Multiplying gives \(t^3=1\). Conversely, for each of these three values and \(\omega=e^{2\pi i/3}\), the factorization is
\[
        \prod_{j=0}^2(x+\omega^j y+\omega^{-j}tz).
\]
The three coefficient vectors are, since \(|t|=1\), mutually orthogonal, as are those for \(xyz\).

\leavevmode\makebox[0pt][l]{\hspace{\dimexpr\linewidth-\parindent+\marginparsep\relax}\raisebox{4pt}[0pt][0pt]{\begin{minipage}[t]{\marginparwidth}\centering
\begin{tikzpicture}[EL,x=1pt,y=1pt,tag/.style={font=\fontsize{8.5}{9}\selectfont,inner sep=.5pt,outer sep=0pt},
  disc/.style={circle,fill=ELcarbon,inner sep=0pt,minimum size=4.6pt},
  ring/.style={circle,draw=ELcarbon,fill=white,line width=.95pt,inner sep=0pt,minimum size=4.6pt},
  block/.style={rectangle,fill=ELcarbon,inner sep=0pt,minimum size=4.3pt}]
\node[disc] at (0,0) {}; \node[disc] at (12,0) {}; \node[disc] at (24,0) {};
\node[ring] at (0,-12) {}; \node[ring] at (12,-12) {}; \node[ring] at (24,-12) {};
\node[block] at (0,-24) {}; \node[block] at (12,-24) {}; \node[block] at (24,-24) {};
\node[tag,anchor=base] at (12,-40) {$xyz$};
\node[tag] at (-13,0) {$L$}; \node[tag] at (-13,-12) {$M$}; \node[tag] at (-13,-24) {$N$}; 
\node[tag] at (0,11) {$0$}; \node[tag] at (12,11) {$1$}; \node[tag] at (24,11) {$2$}; 
\node[disc] at (46,0) {}; \node[block] at (58,0) {}; \node[ring] at (70,0) {};
\node[disc] at (46,-12) {}; \node[block] at (58,-12) {}; \node[ring] at (70,-12) {};
\node[disc] at (46,-24) {}; \node[block] at (58,-24) {}; \node[ring] at (70,-24) {};
\node[tag,anchor=base] at (58,-40) {$t=1$};
\node[tag] at (46,11) {$0$}; \node[tag] at (58,11) {$1$}; \node[tag] at (70,11) {$2$}; 
\node[block] at (0,-56) {}; \node[ring] at (12,-56) {}; \node[disc] at (24,-56) {};
\node[ring] at (0,-68) {}; \node[disc] at (12,-68) {}; \node[block] at (24,-68) {};
\node[disc] at (0,-80) {}; \node[block] at (12,-80) {}; \node[ring] at (24,-80) {};
\node[tag,anchor=base] at (12,-96) {$t=\omega$};
\node[tag] at (-13,-56) {$L$}; \node[tag] at (-13,-68) {$M$}; \node[tag] at (-13,-80) {$N$}; 
\node[ring] at (46,-56) {}; \node[disc] at (58,-56) {}; \node[block] at (70,-56) {};
\node[block] at (46,-68) {}; \node[ring] at (58,-68) {}; \node[disc] at (70,-68) {};
\node[disc] at (46,-80) {}; \node[block] at (58,-80) {}; \node[ring] at (70,-80) {};
\node[tag,anchor=base] at (58,-96) {$t=\omega^2$};
\end{tikzpicture}\par\vspace{2pt}
{\footnotesize In each panel the three points with the same mark lie on one line.\par}
\end{minipage}}}\ignorespaces By unique factorization each nonzero \(u\) has three orthogonal factors. Permuting them gives six orthogonal products of equal norm. Their sum and their signed sum, divided by six, are the symmetric and alternating projections of \(u\). Both have squared norm \(\|u\|^2/6\). The first still gives a cubic vanishing on the nine rays, so it lies in the plane and equals \(Pu\). The second is \(Qu\), where \(Q\) projects onto the line spanned by the signed sum of the six orders of \(ABC\). Hence
\[
 \Tr(PE)=\sum_u\|Pu\|^2=\sum_u\|Qu\|^2=\Tr(QE)\le1 .
\]
Here \(Q\) has rank one and \(E\le I\). The mean acceptance is therefore at most \(1/10\), attained by the six orders since \(6/60=1/10\) by Example~\ref{st:34}.
\end{proof}

Give each copy to a different laboratory. With only classical communication and shared randomness the effect is separable, so the bound \(1/10\) still holds.\cite{Local} Let each laboratory prepare the maximally entangled pair \((\ket{AA}+\ket{BB}+\ket{CC})/\sqrt3\) and run its protocol on one half. For an event \(F\) with effect \(E(F)\), the \(i,j\) entry of the unnormalized state on the retained halves in the product basis is \(\bra j E(F)\ket i/3^3\). Thus the state is \(E(F)^{\mathsf T}/27\). Given the shared randomness and the full finite list of outcomes and messages, each step acts on one local factor. The retained halves are in a product state almost surely, even if the factors are mixed. Averaging, even over continuous outcomes, and transposing preserve separability.

For infinitely many rounds put \(\mu(F)=\Tr E(F)/27\). Finite-round events generate the event \(\sigma\)-algebra. By the monotone class theorem each measurable \(F\) admits finite-round approximations \(G\) with \(\mu(F\triangle G)\) arbitrarily small. The effects of \(F\setminus G\) and \(G\setminus F\) are positive, so \(\|E(F)-E(G)\|\le\Tr E(F\triangle G)=27\mu(F\triangle G)\). The limit is separable since the separable operators of trace one form the compact convex hull of unit product projectors.

Chitambar, Duan, and Hsieh use the alternating line for a related two-qubit bound.\cite{Singlet}

\Needspace{24\baselineskip}
\paragraph{The four triangles.}
The rays in the plane spanned by \(D\) and \(S\) form a Bloch sphere. Where on it do the four triangles of the Hesse pencil lie?

\displaylead The cubic \(xyz\) gives the pole \(S\). For the other three put
\[
    T_j=\frac{\sqrt2\,D-\omega^{-j}S}{\sqrt3},\qquad j=0,1,2.
\]
The amplitude on three copies of \((x,y,z)\) is
\[
    \braket{T_j}{v}=\frac{\sqrt2}{3}\bigl(x^3+y^3+z^3-3\omega^j xyz\bigr),
\]
so \(T_j\) represents the triangle with \(t=\omega^j\). Each \(T_j\) gives yes at \(S\) with chance \(1/3\). The perpendiculars from the three points to the diameter \(SD\) therefore have a common foot \(H\), with \(HD/SD=1/3\) (Figure~\ref{fig:pencil}).

\begin{figure}[!ht]
\centering
\begin{adjustbox}{max width=\linewidth}
\begin{tikzpicture}[EL,x=53.6pt,y=53.6pt]
  \begin{scope}[shift={(0,-0.5)}]
    \coordinate (S) at (-1,0);
    \coordinate (H) at (1/3,0);
    \coordinate (D) at (1,0);
    \coordinate (T) at (1/3,{sqrt(8)/3});
    \draw[EL line] (S) arc[start angle=180,end angle=0,radius=1]--cycle;
    \draw[EL given] (H)--(T)--(D);
    \pic[EL given,angle radius=5.1pt] {right angle=S--T--D};
    \pic[EL given,angle radius=4.7pt] {right angle=D--H--T};
    \draw[EL proof] (S)--(T);
    \ELpoint[below=1pt]{S}{S}
    \ELpoint[below=1pt]{H}{H}
    \ELpoint[below=1pt]{D}{D}
    \ELpoint[above right=0pt]{T}{T_0}
  \end{scope}
  \begin{scope}[shift={(2.79,0)}]
    \coordinate (H) at (0,0);
    \pgfmathsetmacro{\rad}{sqrt(8)/3}
    \draw[EL given] (H) circle[radius=\rad];
    \foreach \j in {0,1,2}{
      \coordinate (T\j) at ({120*\j-75}:\rad);
      \draw[EL given] (H)--(T\j);
    }
    \draw[EL line] (T0)--(T2)--(T1);
    \draw[EL proof] (T0)--(T1);
    \ELpoint[above=2.1pt,xshift=-2.6pt]{H}{H}
    \ELpoint[below]{T0}{T_0}
    \ELpoint[above right=.9pt]{T1}{T_1}
    \ELpoint[above left=.65pt]{T2}{T_2}
  \end{scope}
  \begin{scope}[shift={(5.46,-0.2)}]
    \coordinate (S) at (0,{cos(15)});
    \foreach \j in {0,1,2}{
      \coordinate (T\j) at
        ({sqrt(8)/3*cos(120*\j-75)},
         {sqrt(8)/3*sin(120*\j-75)*sin(15)-cos(15)/3});
    }
    \draw[EL given,dash pattern=on 2.6pt off 1.8pt] (T1)--(T2);
    \draw[EL line] (T0)--(T2)--(S)--(T1);
    \draw[EL proof] (S)--(T0)--(T1);
    \ELpoint[above]{S}{S}
    \ELpoint[below]{T0}{T_0}
    \ELpoint[right]{T1}{T_1}
    \ELpoint[left]{T2}{T_2}
  \end{scope}
\end{tikzpicture}
\end{adjustbox}
\caption{The perpendicular \(HT_0\) in the first view is the radius of the circle in the second. In the third the two heavy chords \(ST_0\) and \(T_0T_1\) meet.}
\label{fig:pencil}
\end{figure}
 
From one point to the next the relative phase changes by a third of a turn. Seen from \(S\), the three points form an equilateral triangle with centre \(H\). The square on a side is three times the square on the radius. The similar triangles in the first view give \(SH/HT_0=HT_0/HD\), as in the proof of Proposition~\ref{st:2}. Hence
\[
 (T_0T_1)^2=3(HT_0)^2=3SH\cdot HD=SH\cdot SD=(ST_0)^2.
\]
All six edges are equal. Bengtsson identifies the tetrahedral symmetry of these four members of the pencil.

\paragraph{Turning one triangle of rays.}
In Figure~\ref{fig:three-trines} turn \(L_0L_1L_2\) through a sixth of a revolution. In \(L_j\) alone replace \(-\omega^j\) by \(-e^{i\pi/3}\omega^j\). By Hughston and Salamon every pair of distinct rays still has transition probability \(1/4\).\cite{Turn} Yet the advantage of a joint measurement disappears. The two fixed triangles of rays force the coefficients of \(x^3,y^3,z^3\) to agree. The new phase factor \(e^{i\pi/3}\) has cube \(-1\), so the new zeros on \(x=0\) satisfy \(y^3=z^3\). Thus the last two coefficients are opposite. As before, the restrictions exclude all terms in exactly two variables. Only \(xyz\) remains. The space of vectors in the symmetric subspace that rule out all nine rays, before the turn the plane of \(D\) and \(S\), has shrunk to a line, so the joint maximum is \(1/10\). Each ray still has a zero coordinate, and the six orders attain this bound.
 \Needspace{14\baselineskip}
\section{Formalization}\label{app:formalization}

A reader can check the five rows of Figure~\ref{fig:all} with one declaration.
For any function \(f\) of a height, \texttt{Solid.height\_sum} adds \(f\) over the vertices with any one of them uppermost. Taking \(f\) to be one at a single height and zero elsewhere counts the dots in a column. Taking \(f(h)=((1+h)/2)^k\) gives, after division by the number of vertices, the chance that all \(k\) tests answer yes. The declaration \texttt{Solid.comparison} gives the two counts \(d\) and \(e\) and the exact increase in this chance at the first change.

\paragraph{Reading the margin.}
The names are short forms of declarations in the namespace \texttt{FairCoin}.
“Assumed” marks a postulate. “Formalized” gives the printed statement,
“Formalized, different route” indicates where the proofs part company,
and “Formalized, stronger” specifies the additional scope.
The file \path{docs/PAPER-COVERAGE.tsv} gives the full names for all
35 numbered items, including the definitions and examples.

\paragraph{Models.}
The radius is one. In the five coordinate sets two vertices are neighbours when their distance is the least positive distance from the first. The proof of Proposition~\ref{st:28} constructs rotations and checks the supporting planes of the pentagons. For the sum of squares and its consequences it suffices that any vertex can be taken to any other by a permutation preserving all scalar products. 

\begin{modern}
In a qubit record, no at \(B\) is yes at the opposite pole. In a qutrit record the complement of a ray has dimension two, so each test carries its own choice of answer.
\par\smallskip
The quantum notes give interpretations and further consequences. The library proves the qubit projector identities, the equivalence between common midpoints and equal mixtures (\texttt{Qubit.equal\_mixtures}) and the trace formula (\texttt{Qubit.trace\_chance}). In Example~\ref{st:34}, \texttt{Qutrit.hesse\_two\_copy} proves equality of the average two-copy states by expanding the square of their distance. The declaration \texttt{Qutrit.hesse\_counts} gives the two counts \(d\) and \(e\). For Theorem~\ref{st:35}, \texttt{Qutrit.Three.sharp\_rates} gives both bounds and both attaining measurements. Lean describes an acceptance effect by a finite family of linear forms whose squared moduli sum to at most the squared norm on every input. For a separable effect the forms can be chosen to be products on simple tensors. The passage from effects to forms, the extension to local protocols, the argument about joint measurements on qubits after Proposition~\ref{st:17}, the tetrahedron in Figure~\ref{fig:pencil}, and the comparison after turning one triangle are proved only in the paper.
\end{modern}

\paragraph{Checking the proofs.}
The package \path{euclid-and-the-fair-coin} uses Lean~4.36.0 and Mathlib.\cite{Software} Its manifest fixes Mathlib at revision \texttt{fc4f59e577fe}. The proofs call Mathlib directly, in particular \texttt{Measure.toSphere} for surface area and \texttt{Fintype.prod\_sum} for the expansion in Lemma~\ref{st:25}. No proof code was copied from another project.

The command \texttt{lake build EuclidCoin.Solution} checks the proofs.
A separate file importing only Mathlib poses seven questions for comparison with the solution. They concern Theorems~\ref{st:6} and~\ref{st:11}, the circle and sphere clauses of Theorem~\ref{st:21}, Theorems~\ref{st:26} and~\ref{st:30}, and Example~\ref{st:34}. The solution imports no part of the separate file.
 
\newgeometry{left=.80in,right=.80in,top=.91in,bottom=1.02in}

\Needspace{9\baselineskip}
\begingroup
\newcommand{\nextnotes}[1]{\par\Needspace{7\baselineskip}\addvspace{1.2\baselineskip}\noindent\hspace*{-\leftmargin}{\large\bfseries #1}\par\nopagebreak\smallskip}
\setlength{\labelsep}{.85em}

\endgroup

\Needspace{18\baselineskip}
\section*{Changelog}
\addcontentsline{toc}{section}{Changelog}
\begingroup
\small
\setlength{\parindent}{0pt}
\setlength{\parskip}{3pt plus 1pt minus .5pt}
\clubpenalty=10000\widowpenalty=10000
\newcommand{\PFcurrent}{\noindent\textbf{This revision.}\enspace\ignorespaces}
\newcommand{\PFversion}[2]{\par\Needspace{3\baselineskip}\addvspace{2pt}\noindent\textbf{Version~#1 (#2).}\enspace\ignorespaces}
\PFversion{4}{26 December 2026} The abstract and Section~\ref{sec:introduction} now say that the paper is expository, and Section~\ref{sec:introduction} names the sources of its main facts. No statement or proof has changed.

\PFversion{3}{24 December 2026} Section~\ref{sec:qutrit} gives both rules for readings on the plane before using them. Proposition~\ref{st:32} distinguishes the chance of yes at $A,B,C$ in order for the cuts in Figure~\ref{fig:cuts} ($1/36$) from the average over a pair of cuts shared by all copies ($1/60$).
Appendix~\ref{app:orders} credits Pl\"ucker for the twelve lines through triples of inflection points and Hesse for grouping them into four triangles.
The proof of Theorem~\ref{st:35} cites Fan and Luan for the uniform mean $1/5$ of the optimal joint test.

\PFversion{2}{21 December 2026} Added margin diagrams of the five solids and a proof
in Appendix~\ref{app:orders} that the four triangles of the Hesse pencil give a regular
tetrahedron on the Bloch sphere. Revised the prose and references. The original
statements and proofs are unchanged.

\PFversion{1}{21 December 2026} First public version.
\par\endgroup

\begin{thebibliography}{99}
\bibitem{Circle} Euclid, III.4. Two chords which bisect one another are diameters.
\bibitem{MeanRatio} Euclid, VI, Definition~3 and VI.30. The whole is to the greater part as the greater is to the less.
\bibitem{Decagon} Euclid, XIII.16 and its porism, for the circle of the five neighbours of an icosahedral vertex.
\bibitem{Faces} Euclid, XIII.17 and its porism. The cube edge is a diagonal of a pentagonal face.
\bibitem{Project} Euclid, XI.8 for \(KT\), and VI.4 for the proportion between the step and its projection.
\bibitem{Pythagoras} Euclid, I.47, first in the plane of \(OKL\) and then in the plane of \(OLG\).
\end{thebibliography}
\end{document}